\documentclass[10pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{cite}
\usepackage{enumerate,needspace}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=156mm,textheight=244mm,centering]{geometry}
\usepackage[
colorlinks=true,
linkcolor=blue,
citecolor=black,
urlcolor=black,
]{hyperref}

\hypersetup{pdftitle={Uniform Lipschitz universality without linear copies of c0},
  pdfauthor={Gang Cai and Longfa Sun},
  pdfsubject={Johnson and Odell, Problem 10},
  pdfkeywords={Lipschitz elasticity, bi-Lipschitz embeddings, equivalent norms, almost isometric embeddings}}
\makeatletter
\@ifundefined{subjclassname@2020}{%
  \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.7\linespacing\@plus.25\linespacing}{.3\linespacing}%
  {\normalfont\bfseries\raggedright}}
\makeatother

\numberwithin{equation}{section}
\newcommand{\byeq}[2]{\overset{\text{\scriptsize\eqref{#1}}}{#2}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\cT}{\mathcal T}
\newcommand{\cV}{\mathcal V}
\newcommand{\cL}{\mathcal L}
\newcommand{\cN}{\mathcal N}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\bl}{b_{\mathrm{Lip}}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\spancl}{\overline{\operatorname{span}}}
\newcommand{\sgn}{\operatorname{sgn}}

\title[Uniform Lipschitz universality]{Uniform Lipschitz universality\\ without linear copies of $c_0$}

\author[Gang Cai]{Gang Cai}
\address[G. Cai]{School of Mathematical Sciences, Chongqing Normal University,
Chongqing 401331, China}
\email{caigang-aaaa@163.com}

\author[Longfa Sun]{Longfa Sun}
\address[L. Sun]{Hebei Key Laboratory of Physics and Energy Technology,
School of Mathematics and Physics, North China Electric Power University,
Baoding 071003, China}
\email{sun.longfa@ncepu.edu.cn}

\thanks{Gang Cai was supported by the National Natural Science Foundation of China
(Grant No.~12571141) and the \mbox{Natural} Science Foundation of Chongqing
(Grant No.~\mbox{CSTB2026NSCQ-GPX308}). Longfa Sun was supported by the Fundamental
Research Funds for the Central Universities (Grant No.~2025MS178).}

\date{}

\begin{document}
\raggedbottom

\begin{abstract}
We construct a separable Banach space $X$ containing no linear copy of
$c_0$ such that, for every equivalent norm $N$ on $X$, $c_0$ embeds
into $(X,N)$ by bi-Lipschitz maps with distortion arbitrarily close to
one. Consequently, for each $K>2$, every separable metric space embeds
into every isomorph of $X$ with distortion less than $K$. This gives
a negative answer to Johnson and Odell's Problem~10 on Lipschitz
elasticity (Ann. of Math., 2005).
\end{abstract}
\maketitle
\widowpenalty=4000
\clubpenalty=4000

\section{Introduction}\label{sec:intro}

Throughout this paper, all Banach spaces are real and all isomorphisms
between Banach spaces are linear. We say that $X$ contains a linear copy of
$Y$ if $Y$ is isomorphic to a closed subspace of $X$.

\subsection{Elasticity and Lipschitz embeddings}

In their study of the Banach--Mazur diameter of an isomorphism class,
Johnson and Odell \cite{JO} introduced the notion of elasticity.
Recall that two Banach spaces $E$ and $F$ are $K$-isomorphic if there
is an isomorphism $T$ of $E$ onto $F$ with $\|T\|\|T^{-1}\|\le K$.
A Banach space $X$ is said to be \emph{elastic} if there is a constant
$K<\infty$ such that every Banach space isomorphic to a subspace of $X$
is $K$-isomorphic to a subspace of $X$. Johnson and Odell proved that every separable
infinite-dimensional elastic Banach space contains a linear copy of $c_0$
\cite[Theorem~7, p.~429]{JO}. Subsequently, Alspach and Sar{\i}
\cite[Theorem~1]{AS} showed that every such space contains a linear
copy of $C[0,1]$.

Let $M$ and $Y$ be metric spaces. A map $F:M\to Y$ is called a
\emph{bi-Lipschitz embedding} if there are constants $0<a\le b<\infty$
such that
\[
 a\,d_M(x,y)\le d_Y(F(x),F(y))\le b\,d_M(x,y)
                         \qquad(x,y\in M).
\]
In this case we say that $F$ has \emph{bounds} $a,b$. We denote by
$\Lip(F)$ the Lipschitz constant of $F$. If $|M|\ge2$, the
\emph{distortion} of $F$ is given by
\[
 \dist(F)=\Lip(F)\Lip(F^{-1}),
\]
where $F^{-1}$ is defined on $F(M)$. We put $\dist(F)=1$ if $|M|\le1$.
The Lipschitz distance between $M$ and $Y$ is defined by
\[
 d_{\mathrm L}(M,Y)=\inf\{\dist(F):F:M\to Y
                     \text{ is a bi-Lipschitz bijection}\},
\]
where $\inf\varnothing=\infty$.

Following Johnson and Odell \cite[p.~434]{JO}, we say that a
Banach space $Y$ is
\emph{Lipschitz $K$-elastic} if for every Banach space $Z$ isomorphic
to $Y$ there is a subset $A$ of $Y$ such that $d_{\mathrm L}(Z,A)\le K$.
If this holds for some $K<\infty$, we say that $Y$ is
\emph{Lipschitz elastic}.

Aharoni \cite[Theorem and Remark, pp.~288--289]{A} proved that
every separable metric space admits a bi-Lipschitz embedding into
$c_0$. His construction takes values in the positive cone $c_0^+$,
and he observed that one can take any $K>6$ as a bound for the
distortion. For embeddings into $c_0^+$, Assouad \cite{Ass} obtained the
bound $3+\varepsilon$ for every $\varepsilon>0$. Pelant
\cite[Theorem~3.1(1), p.~263]{Pel} showed that for every separable
metric space $(M,d)$ there is a map $f:M\to c_0^+$ satisfying
$\tfrac13 d(x,y)\le\|f(x)-f(y)\|_\infty\le d(x,y)$ for all $x,y\in M$.
Thus $\dist(f)\le3$ (see also \cite[Corollary~4.9(a), p.~266]{KL}).
For embeddings into $c_0$, Kalton and Lancien
\cite[Theorem~2.8]{KL} obtained the bound $2$.

Suppose that a separable Banach space $X$ contains a linear copy of
$c_0$. Let $Y$ be an isomorph of $X$ and fix $K>2$. Choose a
linear isomorphism $S$ from $c_0$ onto a subspace of $Y$ and put $p(x):=\|Sx\|_Y$
for $x\in c_0$. Then $p$ is equivalent to $\|\cdot\|_\infty$.
Choose $\eta>0$ so that $1+\eta<K/2$ and put
$\delta:=\eta/(1+\eta)$. By James's nondistortion lemma
\cite[Lemma~2.2, p.~548]{J} applied to $(c_0,p)$, there is a
sequence $(u_i)$ in its unit ball such that
\[
 (1-\delta)\|a\|_\infty
 < p\Big(\sum_i a_i u_i\Big)\le\|a\|_\infty
\]
for every nonzero finitely supported scalar sequence $a=(a_i)$.
Since the finitely supported sequences are dense in $c_0$ and
$(c_0,p)$ is complete, the map $a\mapsto\sum_i a_i u_i$ extends
to a bounded linear operator $U:c_0\to(c_0,p)$. Passing to the
limit gives $(1-\delta)\|a\|_\infty\le p(Ua)\le\|a\|_\infty$
for every $a\in c_0$. Since $S$ is an isometry from $(c_0,p)$
onto its range in $Y$, the linear embedding $T:=S\circ U$ satisfies
$\|T\|\|T^{-1}\|\le(1-\delta)^{-1}=1+\eta<K/2$.
Composing the embedding of a separable metric space into $c_0$
given by Kalton and Lancien with $T$, we obtain an embedding into $Y$
with distortion at most $2\|T\|\|T^{-1}\|<K$.
In particular, $Y$ is Lipschitz $K$-elastic. Johnson and Odell \cite[p.~434]{JO}
obtained a common elasticity constant using the earlier bound
$3+\varepsilon$ and asked the following converse question.

\Needspace{6\baselineskip}
\begin{problem}\label{prob:JO}
\cite[Problem~10, p.~435]{JO}
Let $X$ be a separable infinite-dimensional Banach space. Suppose that
there is a constant $K<\infty$ such that every isomorph of $X$ is
Lipschitz $K$-elastic. Does $X$ contain a linear copy of $c_0$?
\end{problem}

For embeddings into $c_0$, Kalton and Lancien
\cite[Theorem~3.4(ii)]{KL} proved that a separable Banach space
which embeds almost isometrically into $c_0$ by bi-Lipschitz maps
also embeds almost isometrically into $c_0$ by linear maps.
Kalton \cite[Problem~2, p.~21]{KaltonSurvey} asked a related question
for embeddings in the reverse direction. If $c_0$ admits a
bi-Lipschitz embedding into a Banach space $X$, must $X$ contain
a linear copy of $c_0$? Baudier, Lancien, Motakis and Schlumprecht
\cite[Theorem~5.12, \textup{(2)}$\Rightarrow$\textup{(1)}]{BLMS} gave an affirmative answer for
separable infinite-dimensional Banach lattices. If the embedding is onto, then $X$ is isomorphic to
$c_0$ by a theorem of Godefroy, Kalton and Lancien
\cite[Theorem~2.2]{GKL}.

\Needspace{6\baselineskip}
\subsection{Main results}
To answer Problem~\ref{prob:JO} in the negative, it suffices to find
a separable Banach space $X$ containing no linear copy of $c_0$ and
a constant $C<\infty$ such that for every equivalent norm $N$ on $X$
there is a bi-Lipschitz embedding $f_N:c_0\to (X,N)$ with
$\dist(f_N)\le C$. Indeed, let $Z$ be any isomorph of $X$.
By the theorem of Kalton and Lancien \cite[Theorem~2.8]{KL},
there is a bi-Lipschitz embedding $g:Z\to c_0$ with $\dist(g)\le2$. Thus
\[
 Z\xrightarrow{\ g\ }c_0\xrightarrow{\ f_N\ }(X,N),\qquad
 \dist(f_N\circ g)\le\dist(f_N)\dist(g)\le2C.
\]
Since every isomorph of $X$ is linearly isometric to $(X,N)$ for
some $N$, all isomorphs of $X$ are Lipschitz $2C$-elastic.

For a fixed bi-Lipschitz embedding $f:c_0\to X$, let $\dist_N(f)$
denote its distortion as a map into $(X,N)$. If
$0<a\le b$ and $a\|x\|_X\le N(x)\le b\|x\|_X$ for all $x\in X$, then
\[
 \dist_N(f)\le \frac{b}{a}\dist(f).
\]
The ratio $b/a$ need not be bounded as $N$ varies. Thus the estimate
for a fixed $f$ does not give a common distortion bound. We construct
a single space $X$ without a linear copy of $c_0$ for which, by
choosing the embedding separately for each $N$, we can take any
$C>1$. More precisely, we prove the following theorem.

\Needspace{14\baselineskip}
\begin{theorem}\label{thm:main}
There exists a separable infinite-dimensional real Banach space $X$ that contains no linear copy of
$c_0$ and has the following properties.
\begin{enumerate}
\item[\textup{(i)}] For every equivalent norm $N$ on $X$ and every $0<\varepsilon<1$, there is a map
$H:c_0\to X$ such that, for all $x,y\in c_0$,
\begin{equation}\label{eq:goal}
 (1-\varepsilon)\norm{x-y}_\infty
 \le N(H(x)-H(y))\le (1+\varepsilon)\norm{x-y}_\infty.
\end{equation}
\item[\textup{(ii)}] For every $K>2$, every separable metric space admits a bi-Lipschitz embedding into
each linear isomorph of $X$ with distortion less than $K$. In particular, every linear isomorph of $X$
is Lipschitz $K$-elastic.
\end{enumerate}
\end{theorem}

For the space $X$ in Theorem~\ref{thm:main}, part~\textup{(i)} gives
\[
 \inf_{F:c_0\hookrightarrow X}\dist_N(F)=1
 \qquad\text{for every equivalent norm }N\text{ on }X.
\]
Is this infimum attained? By Corollary~\ref{cor:nonattainment}, the
answer is negative for every $N$.

Can the distortion be made arbitrarily close to one simultaneously
for a family of norms? We show in Theorem~\ref{thm:compact} that
\[
 \inf_{F:c_0\hookrightarrow X}\ \sup_{N\in\mathcal F}\dist_N(F)=1
\]
whenever $\mathcal F$ is a nonempty family of equivalent norms on $X$
which is compact in the topology of uniform convergence on the unit
ball of $X$. For each $R>1$, however, there is a countable family
$\mathcal F$ for which this infimum is $R$ (Theorem~\ref{thm:countable}).

After some preliminaries in Section~\ref{sec:prelim}, we select
signed blocks simultaneously for a finite family of norms in
Section~\ref{sec:blocks}. In Section~\ref{sec:lifts} we adapt the
localization argument of \cite{OAI} to construct Lipschitz liftings
for all such selections. We show in Section~\ref{sec:no-c0} that
the spaces in which these liftings take their values contain no linear
copy of $c_0$. In Section~\ref{sec:final} we construct $X$ and deduce
Theorem~\ref{thm:main} from the result for finite families of norms
(Proposition~\ref{prop:finite}).

\Needspace{9\baselineskip}
\section{Preliminaries}\label{sec:prelim}

We write $Y\cong X$ if $Y$ and $X$ are linearly isomorphic and denote
by $S_X$ the unit sphere of $X$. A linear embedding is a bounded
linear operator which is bounded below. Put $\N=\{1,2,\ldots\}$.
For a countable set $I$, we equip
\[
 c_0(I):=\bigl\{u\in\R^I:
    \#\{i\in I:|u_i|\ge\eta\}<\infty\text{ for every }\eta>0\bigr\}
\]
with the supremum norm. We write $c_0:=c_0(\N)$ and denote by $c_{00}$ the subspace of finitely supported sequences.
For $u\in c_0(I)$ we write $\supp u=\{i\in I:u_i\ne0\}$.

For a map $F:M\to Y$ between metric spaces, we put
\[
 \Lip(F):=\sup_{x\ne y}\frac{d_Y(F(x),F(y))}{d_M(x,y)}
 \quad (|M|\ge2)
\]
and $\Lip(F):=0$ if $|M|\le1$. Thus $F$ is a bi-Lipschitz embedding
if and only if it is injective and both $F$ and $F^{-1}:F(M)\to M$
are Lipschitz. If $F$ has bounds $a,b$ and $|M|\ge2$, then
\[
 a\le\frac{1}{\Lip(F^{-1})}
   =\inf_{x\ne y}\frac{d_Y(F(x),F(y))}{d_M(x,y)}
   \le\Lip(F)\le b.
\]
Hence $1\le\dist(F)\le b/a$, also when $|M|\le1$.
Taking the infimum over all bi-Lipschitz embeddings of $M$ into $Y$,
we obtain the quantity
\[
 \bl(M,Y):=\inf_{F:M\hookrightarrow Y}\dist(F)
          =\inf_{A\subseteq Y}d_{\mathrm L}(M,A).
\]

For a Banach space $X$ we put
\[
 \cN(X):=\{N:N\text{ is a norm on }X\text{ equivalent to }\norm{\cdot}_X\},
 \quad X_N:=(X,N)\quad(N\in\cN(X)).
\]
For a bi-Lipschitz embedding $F:M\to X$ and $N\in\cN(X)$ we write
$\dist_N(F)$ for the distortion of $F$ considered as a map into $X_N$.

\Needspace{7\baselineskip}
\subsection{Extension and transfer of norms}

We shall apply the following quantitative form of the norm extension
principle of Pe\l czy\'nski \cite[Proposition~1, pp.~211--212]{Pe} (see also \cite[Lemma~2, p.~425]{JO})
to the graph of a bounded linear operator. We give the explicit formula
for the extension in order to keep track of both constants.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:normextension}
Let $X$ be a Banach space, $E$ a closed subspace of $X$ and $p$ a norm on $E$ such that
\[
 a\norm{e}\le p(e)\le C\norm{e}\quad(e\in E),\quad 0<a\le C.
\]
Then the function
\[
 N(x):=\inf_{e\in E}\bigl(p(e)+C\norm{x-e}\bigr)
\]
is a norm on $X$ that extends $p$ and satisfies
\[
 a\norm{x}\le N(x)\le C\norm{x}\quad(x\in X).
\]
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
Fix $x\in X$. For $t\in\R\setminus\{0\}$, the change of variables $e=tf$ maps $E$ onto itself. Hence
\[
 N(tx)=\inf_{f\in E}\{p(tf)+C\norm{tx-tf}\}
      =|t|\inf_{f\in E}\{p(f)+C\norm{x-f}\}=|t|N(x).
\]
Since $p\ge0$, taking $e=0$ gives $0\le N(0)\le p(0)=0$, so the identity also holds for $t=0$.
For $x,y\in X$ and $e,f\in E$, the vector $e+f$ belongs to $E$. Thus
\begin{align*}
 N(x+y)\le&\,p(e+f)+C\norm{(x-e)+(y-f)}\\
 \le&\,p(e)+C\norm{x-e}+p(f)+C\norm{y-f}.
\end{align*}
Since $e$ and $f$ vary independently, taking the infimum first over $e$ and then over $f$
gives $N(x+y)\le N(x)+N(y)$.
The triangle inequality, together with $p(e)\ge a\norm{e}$ and $C\ge a$, gives
\[
 a\norm{x}\le\inf_{e\in E}\bigl(a\norm{e}+a\norm{x-e}\bigr)
  \le N(x)\le p(0)+C\norm{x}=C\norm{x},
\]
where the upper bound follows by taking $e=0$. In particular, $N$ is an equivalent norm on $X$.
If $x\in E$, then $x-e\in E$ for each $e\in E$, and
\[
 p(x)\le p(e)+p(x-e)\le p(e)+C\norm{x-e}.
\]
Taking the infimum over $e$ gives $p(x)\le N(x)$, and the choice $e=x$ gives the reverse inequality.
Hence $N|_E=p$.
This completes the proof of Lemma~\ref{lem:normextension}.
\end{proof}

We apply Lemma~\ref{lem:normextension} to transfer a norm from the
graph of $Q:E\to U$ to $U$. The error in \eqref{eq:transfer}
is independent of $\|Q\|$.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:transfer}
Let $Q:E\to U$ be a bounded linear operator between Banach spaces. Fix $t>0$ and $R\ge1$, and suppose
that a norm $\nu$ on $E$ satisfies
\[
  |z|:=\max\{t\norm{z}_E,\norm{Qz}_U\}
          \le\nu(z)\le R|z|\quad(z\in E).
\]
Then there is a norm $\Psi$ on $U$ such that, for $u\in U$ and $z\in E$,
\begin{equation}\label{eq:transfer}
 \norm{u}_U\le\Psi(u)\le R\norm{u}_U,\quad
 |\nu(z)-\Psi(Qz)|\le Rt\norm{z}_E.
\end{equation}
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
Equip $E\times U$ with the norm $P$ and identify $E$ with the graph of $Q$ by the map $J$, where
\[
 P(z,u):=\max\{t\norm{z}_E,\norm{u}_U\},\quad Jz:=(z,Qz).
\]

The graph $J(E)$ is closed in $(E\times U,P)$ since $Q$ is continuous and $t>0$.
As $J$ is one-to-one, $p(Jz):=\nu(z)$ defines a norm on $J(E)$. By hypothesis,
\[
 P(Jz)=|z|\le p(Jz)\le R P(Jz)\quad (z\in E).
\]
By Lemma~\ref{lem:normextension} applied to $J(E)$ with $a=1$ and $C=R$, there is a norm
$\widehat\nu$ on $E\times U$ extending $p$ such that $P\le\widehat\nu\le RP$.
Restricting $\widehat\nu$ to $\{0\}\times U$ gives a norm $\Psi$ on $U$ with
\[
 \norm{u}_U=P(0,u)\le\Psi(u):=\widehat\nu(0,u)\le R P(0,u)=R\norm{u}_U.
\]
To estimate the error, fix $z\in E$. The points $Jz$ and $(0,Qz)$ have the same second
coordinate, so $P(Jz-(0,Qz))=t\norm{z}_E$. Since $\widehat\nu(Jz)=p(Jz)=\nu(z)$,
the reverse triangle inequality for $\widehat\nu$ gives
\begin{align*}
 |\nu(z)-\Psi(Qz)|&=|\widehat\nu(Jz)-\widehat\nu(0,Qz)|\\
 &\le\widehat\nu\big(Jz-(0,Qz)\big)=\widehat\nu(z,0)\le R P(z,0)=Rt\norm{z}_E.
\end{align*}
This completes the proof of Lemma~\ref{lem:transfer}.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Signed sums in Banach spaces}

Suppose that $T:c_0\to Y$ is a linear embedding. Let $(e_i)$ be the unit vector basis of $c_0$, and let
$z_i:=Te_i$ and $M:=\norm{T}$. Since $\norm{z_i}_Y\ge\norm{T^{-1}}^{-1}$ and every nonempty finite
signed sum of distinct unit vectors has norm one,
\begin{equation}\label{eq:wuc}
 \inf_i\norm{z_i}_Y>0,\quad
 \left\|\sum_{i\in A}\epsilon_i z_i\right\|_Y\le M
 \quad(A\subset\N\text{ finite},\ \epsilon_i=\pm1).
\end{equation}
Every sequence satisfying \eqref{eq:wuc} is weakly null. Indeed, for every $y^*\in Y^*$,
\[
 \sum_{i=1}^{\infty}|y^*(z_i)|
   =\sup_{n\ge1}\max_{\epsilon_i=\pm1}
        y^*\left(\sum_{i=1}^n\epsilon_i z_i\right)
   \le M\norm{y^*}.
\]

When the norm is a square sum of seminorms, at least one seminorm stays bounded away from zero along a
subsequence of $(z_i)$.

\Needspace{19\baselineskip}
\begin{lemma}\label{lem:square}
Let $(s_a)_{a\ge1}$ be seminorms on $Y$ such that
\[
 \norm{z}_Y^2=\sum_{a\ge1}s_a(z)^2\quad(z\in Y).
\]
If a sequence $(z_i)$ in $Y$ satisfies \eqref{eq:wuc}, then
\[
          \sum_{a\ge1}\sup_i s_a(z_i)^2\le M^2.
\]
In particular, for some $a\in\N$,
\[
 \limsup_i s_a(z_i)>0.
\]
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
For a nonempty finite $A\subset\N$, let
\[
 Z_A:=\sum_{i\in A}\epsilon_i z_i,
\]
where the $\epsilon_i$ are independent symmetric signs. Let $\mathbb E$ denote the average over
$\{-1,1\}^A$. For $i\in A$, averaging over the signs other than $\epsilon_i$ gives
\[
 \mathbb E[Z_A\mid\epsilon_i]
 =\epsilon_i z_i+\sum_{j\in A\setminus\{i\}}\mathbb E[\epsilon_j\mid\epsilon_i]z_j
 =\epsilon_i z_i.
\]
The function $s_a^2$ is convex since $s_a$ is a seminorm and $t\mapsto t^2$ is convex and increasing on
$[0,\infty)$. Hence, by Jensen's inequality,
\[
 \mathbb E[s_a(Z_A)^2\mid\epsilon_i]
 \ge s_a\big(\mathbb E[Z_A\mid\epsilon_i]\big)^2=s_a(\epsilon_i z_i)^2=s_a(z_i)^2.
\]
Averaging over $\epsilon_i$ gives $s_a(z_i)^2\le\mathbb E\,s_a(Z_A)^2$ for every $i\in A$.
For fixed $a$ the expectation $\mathbb E\,s_a(Z_A)^2$ is independent of $i$. We may
therefore maximize over $i\in A$ before summing over $a$. Interchanging the sum and the
finite average, we have
\[
 \sum_a\max_{i\in A}s_a(z_i)^2
 \le\sum_a\mathbb E\,s_a(Z_A)^2
  =\mathbb E\sum_a s_a(Z_A)^2
  =\mathbb E\norm{Z_A}_Y^2\byeq{eq:wuc}{\le} M^2.
\]
For $A=\{1,\ldots,n\}$ and each fixed $a$, the nonnegative quantities
$\max_{1\le i\le n}s_a(z_i)^2$ increase with $n$.
Thus, by the monotone convergence theorem,
\[
 \sum_a\sup_i s_a(z_i)^2
   =\lim_{n\to\infty}\sum_a\max_{1\le i\le n}s_a(z_i)^2\le M^2.
\]
In particular, the sequence $(\sup_i s_a(z_i)^2)_a$ is summable.
If $s_a(z_i)\to0$ as $i\to\infty$ for every $a$, then
the dominated convergence theorem applied to the sum over $a$ with
this majorant would give
\[
 \norm{z_i}_Y^2=\sum_a s_a(z_i)^2\to0,
\]
contrary to $\inf_i\norm{z_i}_Y>0$ in \eqref{eq:wuc}.
This completes the proof of Lemma~\ref{lem:square}.
\end{proof}

\Needspace{9\baselineskip}
\section{Selection of disjoint signed blocks}\label{sec:blocks}

In our application of Lemma~\ref{lem:transfer}, $U$ will be a space of
the form $c_0(\Omega_m)$. Given finitely many equivalent norms on $U$,
we seek a common sequence of disjointly supported signed blocks on
whose closed linear span each norm is almost a scalar multiple of
the supremum norm. The choice of $m$ depends only on the number of
norms, their common equivalence bound and the prescribed accuracy.

For the construction in Section~\ref{sec:lifts} we also need to allow
overlapping supports. We prescribe a set of possible supports for each
index $\gamma$ so that, on choosing one block for each $\gamma$, at
most $m$ of the blocks are nonzero at any given coordinate.

Let $\Gamma$ be a countably infinite index set and $m\in\N$. Define
\[
 \Omega_m:=\{(D,n):D\subseteq\Gamma,\ 1\le |D|\le m,\ n\in\N\}.
\]
For $F\subseteq\Gamma$ with $|F|\le m$, let
\[
 S(F):=\{(D,n)\in\Omega_m:F\subseteq D\},\quad
 S(\varnothing)=\Omega_m.
\]
A \emph{signed block} is a finitely supported vector in $c_0(\Omega_m)$ with entries in $\{-1,0,1\}$.
For each $\gamma\in\Gamma$, let
\[
 \mathcal A_\gamma:=\{v:v\text{ is a signed block},\
                         \supp v\subseteq S(\{\gamma\})\}.
\]
Clearly, $\mathcal A_\gamma$ is countable and $0\in\mathcal A_\gamma$ for each $\gamma$. Given a
selection $p=(p_\gamma)_{\gamma\in\Gamma}$, where $p_\gamma\in\mathcal A_\gamma$, put
\begin{equation}\label{eq:program}
    J_p u:=\sum_{\gamma\in\Gamma}u_\gamma p_\gamma
                   \quad(u\in c_0(\Gamma)).
\end{equation}
Fix $w=(D,n)\in\Omega_m$. Since $p_\gamma(w)=0$ whenever $\gamma\notin D$, for every nonempty finite
subset $A$ of $\Gamma$ we have
\[
 \left|\sum_{\gamma\in A}u_\gamma p_\gamma(w)\right|
 \le\sum_{\gamma\in A\cap D}|u_\gamma|
 \le |D|\max_{\gamma\in A}|u_\gamma|.
\]
Taking the supremum over $w\in\Omega_m$ and using $|D|\le m$, we obtain
\[
 \left\|\sum_{\gamma\in A}u_\gamma p_\gamma\right\|_\infty
 \le m\max_{\gamma\in A}|u_\gamma|.
\]
Given $\eta>0$, put $A_\eta:=\{\gamma:|u_\gamma|\ge\eta/m\}$. Since $u\in c_0(\Gamma)$, $A_\eta$ is
finite. The preceding estimate gives $\norm{\sum_{\gamma\in A}u_\gamma p_\gamma}_\infty<\eta$ whenever
$A\cap A_\eta=\varnothing$. By the Cauchy criterion for unconditional
convergence in a Banach space, the series in \eqref{eq:program} converges
unconditionally in $c_0(\Omega_m)$. Since every finite subsum has norm at most
$m\norm{u}_\infty$, passing to the limit gives $\norm{J_p}\le m$.

For a suitable choice of $p$ the supports are pairwise disjoint and
the following estimates hold simultaneously for all the given norms.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:block}
Fix $r\in\N$ and $R\ge1$. Let $\Psi_1,\ldots,\Psi_r$ be norms on $c_0(\Omega_m)$ satisfying
\[
      \norm{v}_\infty\le\Psi_i(v)\le R\norm{v}_\infty
            \quad(v\in c_0(\Omega_m),\ 1\le i\le r).
\]
Let $0<\tau<1/5$ and suppose that $R^r(1-\tau)^m<1$. Then there exist $b_1,\ldots,b_r\in[1,R]$ and a
selection $p=(p_\gamma)_{\gamma\in\Gamma}$, with $p_\gamma\in\mathcal A_\gamma$ and with nonempty
pairwise disjoint supports, such that, for all $u\in c_0(\Gamma)$ and $1\le i\le r$,
\begin{equation}\label{eq:block}
  (1-5\tau)b_i\norm{u}_\infty\le\Psi_i(J_pu)
             \le(1+\tau)b_i\norm{u}_\infty.
\end{equation}
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
\textbf{Step}~\textit{1.} We show that it suffices to consider signed blocks when taking the
supremum of $\Psi_i$ over the unit ball of a coordinate subspace of $c_0(\Omega_m)$.

Enumerate $\Omega_m$, and denote the set of its first $k$ elements by $L_k$. For $|F|\le m$ and $1\le i\le r$, let
\begin{align*}
 b_{i,k}(F):=&\sup\{\Psi_i(v):\norm{v}_\infty\le1,\
                       \supp v\subseteq S(F)\setminus L_k\},\\
 b_i(F):=&\lim_{k\to\infty}b_{i,k}(F).
\end{align*}
Since $S(F)\setminus L_{k+1}$ is infinite, we can take a unit vector supported in this set. By the
hypotheses on $\Psi_i$ and the inclusion $L_k\subset L_{k+1}$, we have
\[
 1\le b_{i,k+1}(F)\le b_{i,k}(F)\le R.
\]
In particular, $b_i(F)$ is well defined. Fix $v\in c_0(\Omega_m)$ with $\norm{v}_\infty\le1$ and
$\supp v\subseteq S(F)\setminus L_k$. The truncations $v_n:=v\ind_{L_n}$ satisfy
\[
 \supp v_n\subseteq S(F)\setminus L_k,\quad
 \norm{v_n}_\infty\le1,\quad
 \Psi_i(v-v_n)\le R\sup_{w\notin L_n}|v(w)|\to0.
\]
On each nonempty finite $A\subseteq S(F)\setminus L_k$, convexity implies that
\[
 \sup_{\substack{\supp v\subseteq A\\\norm{v}_\infty\le1}}\Psi_i(v)
 =\max_{\epsilon\in\{-1,1\}^A}
       \Psi_i\left(\sum_{w\in A}\epsilon_w e_w\right),
\]
where $e_w$ is the unit vector at $w$. Indeed, for $\supp v\subseteq A$ and $\norm{v}_\infty\le1$, we define
\[
 \lambda_\epsilon:=\prod_{w\in A}\frac{1+\epsilon_w v(w)}{2}
 \quad(\epsilon\in\{-1,1\}^A).
\]
Summation over the two choices of each sign gives
\[
 \lambda_\epsilon\ge0,\quad
 \sum_\epsilon\lambda_\epsilon=1,\quad
 \sum_\epsilon\lambda_\epsilon\epsilon_w=v(w)\quad(w\in A).
\]
Thus $v$ is a convex combination of the vertices of the cube on $A$. More precisely,
\[
 \Psi_i(v)=\Psi_i\left(\sum_\epsilon\lambda_\epsilon\sum_{w\in A}\epsilon_w e_w\right)
 \le\sum_\epsilon\lambda_\epsilon\Psi_i\left(\sum_{w\in A}\epsilon_w e_w\right)
 \le\max_\epsilon\Psi_i\left(\sum_{w\in A}\epsilon_w e_w\right).
\]
Every vertex belongs to the set over which the supremum is taken, giving the reverse inequality.
Applying the vertex bound to each nonzero truncation $v_n$ with $A=\supp v_n$ and
using $\Psi_i(v_n)\to\Psi_i(v)$, we see that the supremum defining $b_{i,k}(F)$
is unchanged if we restrict it to signed blocks.

\Needspace{4\baselineskip}
\textbf{Step}~\textit{2.} We choose a single set $F$ for which adjoining any one label
reduces each of the limits $b_i(F)$ defined in Step~1 by at most $\tau b_i(F)$.
More precisely, we claim that some $F\subseteq\Gamma$ with $|F|<m$ satisfies
\begin{equation}\label{eq:stop}
 b_i(F\cup\{\gamma\})\ge(1-\tau)b_i(F)
                   \quad(\gamma\in\Gamma,\ 1\le i\le r).
\end{equation}
Put $F_0=\varnothing$ and, for $|F|\le m$, let
\[
 P(F):=\prod_{i=1}^r b_i(F).
\]
Suppose that $F_j$ has been chosen with $|F_j|=j<m$ and that \eqref{eq:stop} fails for $F_j$. Since
adjoining an element of $F_j$ leaves $F_j$ unchanged, we can choose $\gamma\notin F_j$ and $1\le i\le
r$ such that
\[
 F_{j+1}=F_j\cup\{\gamma\},\quad b_i(F_{j+1})<(1-\tau)b_i(F_j).
\]
For every $s\le r$ and every $k$, the inclusion $S(F_{j+1})\subseteq S(F_j)$ gives $b_{s,k}(F_{j+1})\le
b_{s,k}(F_j)$. Letting $k\to\infty$ and using $b_s(F_j)\ge1$ for each $s$, we get
\[
 \frac{P(F_{j+1})}{P(F_j)}
 =\prod_{s=1}^r\frac{b_s(F_{j+1})}{b_s(F_j)}
 \le\frac{b_i(F_{j+1})}{b_i(F_j)}<1-\tau,
 \qquad P(F_{j+1})<(1-\tau)P(F_j).
\]
If the construction reached $F_m$, we would have
\[
       1\le P(F_m)<(1-\tau)^m P(\varnothing)
          \le (1-\tau)^m R^r<1.
\]
Thus the construction stops at some $F=F_j$ with $j<m$, and this set satisfies \eqref{eq:stop}.

\Needspace{4\baselineskip}
\textbf{Step}~\textit{3.} Fix $F$ as in Step~2 and put $b_i:=b_i(F)$. For each $\gamma$
we shall choose one block for each norm $\Psi_i$ and add these $r$ blocks to form $p_\gamma$.
We arrange that the supports of all the blocks, as both $\gamma$ and $i$ vary, are pairwise disjoint.
To bound all the norms from above on the same tail, use $b_{i,k}(F)\downarrow b_i\ge1$ and
the finiteness of $\{1,\ldots,r\}$ to choose $k_0$ such that
\[
 b_{i,k_0}(F)\le(1+\tau)b_i\quad(1\le i\le r).
\]
Enumerate $\Gamma\times\{1,\ldots,r\}$. At stage $(\gamma,i)$, the union of the supports of the
previously chosen blocks is finite. Choose $k\ge k_0$ so that $L_k$ contains this union.
Since $|F|<m$, we have $|F\cup\{\gamma\}|\le m$, and hence
\[
 b_{i,k}(F\cup\{\gamma\})\ge b_i(F\cup\{\gamma\})
 \byeq{eq:stop}{\ge}(1-\tau)b_i>(1-2\tau)b_i.
\]
By Step~1, $b_{i,k}(F\cup\{\gamma\})$ is a supremum over signed blocks. Since it is
strictly greater than $(1-2\tau)b_i$, we can choose such a block $p_{\gamma,i}$ satisfying
\[
 \supp p_{\gamma,i}\subseteq S(F\cup\{\gamma\})\setminus L_k,
 \quad \Psi_i(p_{\gamma,i})>(1-2\tau)b_i.
\]
The lower estimate ensures that every $p_{\gamma,i}$ is nonzero, and the choice of $k$ makes their
supports pairwise disjoint. In particular, the sum over $i$ is again a signed block. Since
$S(F\cup\{\gamma\})\subseteq S(\{\gamma\})$, we have
\[
 p_\gamma:=\sum_{i=1}^r p_{\gamma,i}\in\mathcal A_\gamma.
\]
Thus the supports of the $p_\gamma$ are nonempty and pairwise disjoint.
If $w\in\supp p_\gamma$, then $(J_pu)(w)=u_\gamma p_\gamma(w)$ by \eqref{eq:program}, and
$|p_\gamma(w)|=1$. Outside the union of these supports $J_pu$ vanishes. Hence
\[
 \norm{J_pu}_\infty=\sup_{\gamma\in\Gamma}|u_\gamma|
     =\norm{u}_\infty,\quad
 \supp J_pu\subseteq S(F)\setminus L_{k_0}.
\]
For $u\ne0$, the vector $J_pu/\norm{u}_\infty$ belongs to the set defining $b_{i,k_0}(F)$.
Consequently, for all $u\in c_0(\Gamma)$,
\[
 \Psi_i(J_pu)\le b_{i,k_0}(F)\norm{J_pu}_\infty
              \le(1+\tau)b_i\norm{u}_\infty.
\]

For the lower bound, we shall compare $\Psi_i(J_pu)$ with the norm of the block
$p_{\gamma,i}$ chosen for $\Psi_i$ at an index $\gamma$ where $|u_\gamma|$ is maximal.
Let $\norm{u}_\infty=1$. As $u\in c_0(\Gamma)$, the supremum is attained on
the finite set $\{\gamma:|u_\gamma|\ge1/2\}$. Fix $\gamma$ with $|u_\gamma|=1$ and, for each $1\le i\le
r$, put
\[
 v_i:=2u_\gamma p_{\gamma,i}-J_pu.
\]
On $\supp p_{\gamma,i}$ only the block $p_{\gamma,i}$ contributes to $J_pu$, so $(J_pu)(w)=u_\gamma
p_{\gamma,i}(w)$ there. Hence
\[
 v_i(w)=
 \begin{cases}
 (J_pu)(w),&w\in\supp p_{\gamma,i},\\
 -(J_pu)(w),&w\notin\supp p_{\gamma,i}.
 \end{cases}
\]
In particular, $\norm{v_i}_\infty=1$ and $\supp v_i=\supp J_pu\subseteq S(F)\setminus L_{k_0}$.
Applying the definition of $b_{i,k_0}(F)$ once more, we get
\[
 \Psi_i(v_i)\le b_{i,k_0}(F)\le(1+\tau)b_i.
\]
Since $J_pu+v_i=2u_\gamma p_{\gamma,i}$ and $|u_\gamma|=1$, the triangle inequality gives
\begin{align*}
 \Psi_i(J_pu)&\ge\Psi_i(J_pu+v_i)-\Psi_i(v_i)
             =2\Psi_i(p_{\gamma,i})-\Psi_i(v_i)\\
 &\ge\big[2(1-2\tau)-(1+\tau)\big]b_i=(1-5\tau)b_i.
\end{align*}
For $u\ne0$, apply the estimate just proved to $u/\norm{u}_\infty$.
By the linearity of $J_p$ and the homogeneity of $\Psi_i$, we obtain
the lower bound in \eqref{eq:block} for every nonzero $u\in c_0(\Gamma)$.
Both bounds hold with equality at $u=0$.
This completes the proof of Lemma~\ref{lem:block}.
\end{proof}

\Needspace{6\baselineskip}
\begin{remark}
In estimating $\Psi_i(v_i)$ we used the bound for $\Psi_i$ on the entire unit ball of
$c_0(S(F)\setminus L_{k_0})$. No invariance of $\Psi_i$ under changes of signs is required.
\end{remark}

\Needspace{9\baselineskip}
\section{Localized Lipschitz maps and their liftings}\label{sec:lifts}

The selection $p$ in Lemma~\ref{lem:block} depends on the norms
$\Psi_1,\ldots,\Psi_r$. We shall obtain these norms by applying
Lemma~\ref{lem:transfer} to an operator $Q:E\to c_0(\Omega_m)$. Thus
both $E$ and $Q$ must be chosen before $p$.

For $\lambda\ge10$ we first construct a bi-Lipschitz embedding
$g:c_0\to c_0(\Gamma)$ whose distortion tends to one as
$\lambda\to\infty$. For each $m\in\N$ we then construct a separable
Banach space $E=E(m,\lambda)$ and a bounded linear operator
$Q:E\to c_0(\Omega_m)$ such that, for every selection $p$ in
Section~\ref{sec:blocks}, there is a map $V_p:c_0\to E$ satisfying
\[
 QV_p=J_pg,\qquad \Lip(V_p)\le3.
\]

\Needspace{7\baselineskip}
\subsection{Localized coordinates on \texorpdfstring{\ensuremath{c_0}}{c0}}\label{sec:ramps}

Following the localization argument in \cite[Sections~3 and~5]{OAI},
we associate with each coordinate $x_k$ a family of functions depending
only on $x_k$ and an initial segment of $x$. The possible lengths of
this segment are determined by $|x_k|$.

Let $B$ be the closed unit ball of $c_0$. For $x\in B$ and $j\ge1$, let $\pi_jx:=(x_1,\ldots,x_j)$,
with $\pi_0x$ the empty tuple. Fix $\lambda\ge10$ and define
\[
 d_j:=2^{-j},\quad \rho_j:=e^{-\lambda j},\quad
 \ell_j:=e^{-\lambda(j+2)}\quad(j\ge0).
\]
Let $\Xi_j:=([-1,1]\cap d_j\Z)^j$ for $j\ge1$, and let $\Xi_0$ consist of the empty tuple. Define the set of labels by
\[
 \Gamma:=\{(k,j,\xi): k\in\N,\ j\in\N\cup\{0\},\ \xi\in\Xi_j\}.
\]
Let $t_+:=\max\{t,0\}$. To select the levels $j$ associated with $r=|x_k|$, we define
\[
 \beta(t):=\min\{1,(2-2|t|)_+\}\quad(t\in\R)
\]
and, for $0<r\le1$, define
\[
 a(r):=\big(\lambda^{-1}\log\left(\frac{1}{r}\right)-1\big)_+,\quad
 \theta_j(r):=\beta(a(r)-j),\quad \theta_j(0):=0.
\]
Fix $0<r\le1$ and put $t:=\lambda^{-1}\log(1/r)$. Choosing a nonnegative integer $j$ nearest to $a(r)$,
we have $|a(r)-j|\le1/2$ and hence $\theta_j(r)=1$. Now let $j$ be any nonnegative
integer with $\theta_j(r)>0$. Then $|a(r)-j|<1$. If $t\le1$, then $a(r)=0$ and $j=0$.
If $t>1$, then $|t-1-j|<1$. Thus, whenever $\theta_j(r)>0$, we have
\[
 j\le\lambda^{-1}\log\left(\frac{1}{r}\right)<j+2,\quad
 \ell_j<r\le\rho_j.
\]
Let $v_{0,\xi}:=1$ and, for $j\ge1$, let
\[
 v_{j,\xi}(x):=\min\{1,(2-d_j^{-1}\norm{\pi_jx-\xi}_\infty)_+\}.
\]
For $\gamma=(k,j,\xi)$, let
\[
 f_\gamma(x):=x_k\theta_j(|x_k|)v_{j,\xi}(x),\quad
 I_\gamma:=\{1,\ldots,j\}\cup\{k\}.
\]
It follows that $f_\gamma$ depends only on $x|_{I_\gamma}$ and that $\norm{f_\gamma}_\infty\le\rho_j$.
Denote by $\supp f_\gamma$ the closure in $B$ of $\{x:f_\gamma(x)\ne0\}$. Taking closures in the
restrictions imposed by $\theta_j$ and $v_{j,\xi}$ gives
\begin{equation}\label{eq:support}
 x\in\supp f_\gamma\ \Longrightarrow\
 |x_k|\ge\ell_j,\quad \norm{\pi_jx-\xi}_\infty\le 2d_j.
\end{equation}
For $j=0$, the condition on $\pi_j$ is vacuous. To see that $(f_\gamma)_{\gamma\in\Gamma}$ defines a map into
$c_0(\Gamma)$, fix $x\in B$ and $\eta>0$. Then
\[
 \{\gamma:|f_\gamma(x)|\ge\eta\}
 \subseteq\{(k,j,\xi)\in\Gamma:\rho_j\ge\eta,\ |x_k|\ge\ell_j\}.
\]
Only finitely many $j$ satisfy $\rho_j\ge\eta$. For each such $j$, only finitely many $k$ satisfy
$|x_k|\ge\ell_j$, since $x\in c_0$. Each $\Xi_j$ is finite as well. We may therefore define
\[
 f:B\to c_0(\Gamma),\quad f(x):=(f_\gamma(x))_{\gamma\in\Gamma}.
\]

For a map $V:B\to E$ into a Banach space $E$, let $\widetilde V:c_0\to E$ be the positively homogeneous
extension of the restriction of $V$ to the unit sphere. Explicitly,
\[
   \widetilde V(0):=0,\quad
   \widetilde V(x):=\norm{x}_\infty V(\frac{x}{\norm{x}_\infty})\quad(x\ne0).
\]
Put $g:=\widetilde f$. The following lemma gives the estimates for $g$ and for the positively
homogeneous extensions used in the construction of the liftings.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:radial}
With the above notation, the following assertions hold.
\begin{enumerate}
\item[\textup{(i)}] Each coordinate satisfies
\[
 \Lip(f_\gamma)\le2\quad(\gamma\in\Gamma).
\]
\item[\textup{(ii)}] Let $\Delta_\lambda:=4/\lambda+4e^{-\lambda}<1$. Then
\begin{equation}\label{eq:g-bounds}
 (1-\Delta_\lambda)\norm{x-y}_\infty
   \le\norm{g(x)-g(y)}_\infty
   \le (1+\Delta_\lambda)\norm{x-y}_\infty
                       \quad(x,y\in c_0).
\end{equation}
\item[\textup{(iii)}] If $V:B\to E$ satisfies $V(0)=0$ and $\Lip(V)\le1$, then
\[
 \Lip(\widetilde V)\le3.
\]
\end{enumerate}
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
We first prove \textup{(ii)}, keeping track of the change in the coordinates under normalization.
For $z\in c_0$, put
\[
 z':=\begin{cases}
 \frac{z}{\norm{z}_\infty},& z\ne0,\\
 0,& z=0.
 \end{cases}
\]
Fix $x,y\in c_0$ and define
\[
 D:=\norm{x-y}_\infty,\quad r:=\norm{x}_\infty,\quad s:=\norm{y}_\infty.
\]
Since $x=rx'$ and $y=sy'$, the identity $s(x'-y')=(s-r)x'+x-y$ and the reverse triangle inequality give
\[
 |r-s|\le D,\quad
 s\norm{x'-y'}_\infty\le |s-r|\norm{x'}_\infty+D\le 2D.
\]
Fix $\gamma=(k,j,\xi)$. Interchanging $x$ and $y$ if necessary, assume that $u:=|x_k|\ge v:=|y_k|$.
By the definition of the homogeneous extension, we have
\[
 A_z:=\theta_j(|z'_k|)v_{j,\xi}(z'),\quad
 g_\gamma(z)=z_k A_z\quad(z\in c_0),\quad A_0=0.
\]

Suppose first that $v>0$, so that $u,r,s$ are all positive. For $a\ge b>0$, the inequality $\log t\le
t-1$ gives $b\log(a/b)\le a-b$. Interchanging $a$ and $b$ when necessary gives
\[
 \min\{a,b\}|\log\left(\frac{a}{b}\right)|\le|a-b|\quad(a,b>0).
\]
Since the positive part is $1$-Lipschitz and $\Lip(\beta)\le2$,
\[
 |\theta_j\left(\frac{u}{r}\right)-\theta_j\left(\frac{v}{s}\right)|
 \le\frac{2}{\lambda}\left|\log\left(\frac{u}{v}\right)-\log\left(\frac{r}{s}\right)\right|.
\]
Since $v\le u\le r$ and $v\le s$, we have $v\le\min\{r,s\}$. Multiplying by $v$ and using
the logarithmic estimate for $(u,v)$ and $(r,s)$ together with $u-v\le D$, we have
\begin{align*}
 v\left|\theta_j\left(\frac{u}{r}\right)-\theta_j\left(\frac{v}{s}\right)\right|
 &\le\frac{2v}{\lambda}\left(\log\frac{u}{v}+\left|\log\frac{r}{s}\right|\right)\\
 &\le\frac{2}{\lambda}(u-v+|r-s|)\le\frac{4D}{\lambda}.
\end{align*}
For the other factor in $A_z$, note that $\theta_j(v/s)>0$ implies $v/s\le\rho_j$.
Thus $v\theta_j(v/s)\le s\rho_j$ in all cases. For $j\ge1$, the inequalities
$\Lip(v_{j,\xi})\le d_j^{-1}$ and $s\norm{x'-y'}_\infty\le2D$ give
\begin{align*}
 v\theta_j\left(\frac{v}{s}\right)|v_{j,\xi}(x')-v_{j,\xi}(y')|
 &\le\frac{\rho_j}{d_j}s\norm{x'-y'}_\infty\\
 &\le 2(2e^{-\lambda})^jD\le 4e^{-\lambda}D,
\end{align*}
where the last inequality follows from $2e^{-\lambda}<1$. For $j=0$ the left-hand side vanishes.
To combine the two estimates, write
\begin{align*}
 A_x-A_y =&\,\big(\theta_j\left(\frac{u}{r}\right)-\theta_j\left(\frac{v}{s}\right)\big)v_{j,\xi}(x')\\
 &+\theta_j\left(\frac{v}{s}\right)\big(v_{j,\xi}(x')-v_{j,\xi}(y')\big).
\end{align*}
Multiplying by $v=|y_k|$ and using $0\le v_{j,\xi}\le1$ gives
\begin{equation}\label{eq:main-coordinate}
 \left|g_\gamma(x)-g_\gamma(y)-(x_k-y_k)A_x\right|
       =v|A_x-A_y|\le\frac{4D}{\lambda}+4e^{-\lambda}D=\Delta_\lambda D.
\end{equation}
If $v=0$, then $y_k=g_\gamma(y)=0$, so \eqref{eq:main-coordinate} still holds. Since $0\le A_x\le1$,
for each $\gamma=(k,j,\xi)$ we have
\[
 |g_\gamma(x)-g_\gamma(y)|\byeq{eq:main-coordinate}{\le} |x_k-y_k|A_x+\Delta_\lambda D
 \le |x_k-y_k|+\Delta_\lambda D\le(1+\Delta_\lambda)D.
\]
Although the order of $x$ and $y$ may depend on $\gamma$, the bound
$(1+\Delta_\lambda)D$ is unchanged when $x$ and $y$ are interchanged. Taking
the supremum over $\gamma$ gives the upper estimate in \eqref{eq:g-bounds}.

To prove the lower estimate, assume that $D>0$. Since $x-y\in c_0$, we can choose $k$ with
$|x_k-y_k|=D$. Interchanging $x$ and $y$ if necessary, assume that $u=|x_k|\ge|y_k|=v$. Then $u>0$.
Choose $j$ nearest to $a(u/r)$ and obtain $\xi\in\Xi_j$ by rounding each coordinate of $\pi_jx'$ to a
nearest multiple of $d_j$. For $j=0$ take the empty tuple. Thus
\[
 \theta_j\left(\frac{u}{r}\right)=1,\quad
 \norm{\pi_jx'-\xi}_\infty\le \frac{d_j}{2}\quad(j\ge1).
\]
It follows that $v_{j,\xi}(x')=1$, also when $j=0$. For this choice of $\gamma$ we have $A_x=1$.
The reverse triangle inequality now gives
\[
 \norm{g(x)-g(y)}_\infty\ge |g_\gamma(x)-g_\gamma(y)|
 \byeq{eq:main-coordinate}{\ge}|x_k-y_k|-\Delta_\lambda D
 =(1-\Delta_\lambda)D.
\]

This proves \textup{(ii)}. For \textup{(i)} we estimate $f_\gamma$ directly on $B$,
without normalizing $x$ and $y$. Fix $\gamma=(k,j,\xi)$ and assume again that
$u=|x_k|\ge v=|y_k|$. If $v>0$, using once more that the positive part is
$1$-Lipschitz and $\Lip(\beta)\le2$, and then applying $v\log(u/v)\le u-v$, we get
\[
 v|\theta_j(u)-\theta_j(v)|
  \le\frac{2v}{\lambda}\log\frac{u}{v}\le\frac{2}{\lambda}(u-v).
\]
For $v=0$ the left-hand side vanishes. To estimate the variation of $v_{j,\xi}$, we use
$v\theta_j(v)\le\rho_j$ together with $\Lip(v_{j,\xi})\le d_j^{-1}$ for $j\ge1$
and $v_{0,\xi}=1$. Thus
\begin{align*}
 |f_\gamma(x)-f_\gamma(y)| \le& D+v|\theta_j(u)-\theta_j(v)|
          +v\theta_j(v)|v_{j,\xi}(x)-v_{j,\xi}(y)|\\
  \le& D+\frac{2}{\lambda}(u-v)+\ind_{\{j\ge1\}}\frac{\rho_j}{d_j}D\\
 \le& (1+\frac{2}{\lambda}+2e^{-\lambda})D\le2D.
\end{align*}
Finally, let $V$ be as in \textup{(iii)}. For arbitrary $x,y\in c_0$, put
$r=\norm{x}_\infty$, $s=\norm{y}_\infty$ and $D=\norm{x-y}_\infty$. Since $V(0)=0$
and $\Lip(V)\le1$, we have $\norm{V(x')}_E\le\norm{x'}_\infty\le1$. Using
$|r-s|\le D$ and $s\norm{x'-y'}_\infty\le2D$ as in the proof of \textup{(ii)}, we obtain
\begin{align*}
 \norm{\widetilde V(x)-\widetilde V(y)}_E
 &=\norm{(r-s)V(x')+s(V(x')-V(y'))}_E\\
 &\le |r-s|\norm{V(x')}_E+s\norm{V(x')-V(y')}_E\\
 &\le D+s\norm{x'-y'}_\infty\le 3D.
\end{align*}
This completes the proof of Lemma~\ref{lem:radial}.
\end{proof}

\Needspace{7\baselineskip}
\subsection{The auxiliary Banach spaces}\label{sec:tests}

Fix $m\in\N$ and $\lambda\ge10$. Let
\[
 P:=\prod_{\gamma\in\Gamma}\mathcal A_\gamma
\]
be the set of all selections, including those with zero blocks or
overlapping supports. We give each $\mathcal A_\gamma$ the discrete
topology and $P$ the product topology.

To construct $E(m,\lambda)$ we modify the tests in
\cite[Sections~5--7]{OAI} by allowing the coefficient of a test with
label $\gamma$ to depend on $p_\gamma$. We first define two linear
operators on functions of finitely many coordinates. The first makes
a function constant in a neighborhood of a given point, and the
second is the difference between the modified function and the original
one. We use both operators to estimate signed sums in
Section~\ref{sec:no-c0}.

For $\gamma=(k,j,\xi)$, let $I:=I_\gamma$. We identify $[-1,1]^I$ with the subset of $B$ consisting of
vectors supported in $I$. For a function $u$ on the cube, we use the same letter for the function
$x\mapsto u(x|_I)$ on $B$. This identification preserves both the supremum norm and the Lipschitz
constant because coordinate restriction is contractive and extension by zero is isometric. For
$e=2^{-a}$, $a\in\N$, let
\[
 \mathcal G_e(I):=\big([-1,1]\cap(\frac{e}{8})\Z\big)^I,\quad
 \chi_q(z):=\min\{1,(\frac{2\norm{z-q}_\infty}{e}-1)_+\}
                    \quad(q\in\mathcal G_e(I)).
\]
By rounding each coordinate to the nearest grid point, we obtain
\[
 \sup_{z\in[-1,1]^I}\min_{q\in\mathcal G_e(I)}
      \norm{z-q}_\infty\le \frac{e}{16}.
\]
For a Lipschitz function $u$ on the cube, define
\begin{align*}
 (G_{q,e}u)(z):=&u(q)+\chi_q(z)\big(u(z)-u(q)\big),\\
 R_{q,e}u:=&G_{q,e}u-u.
\end{align*}
Let $G:=G_{q,e}$ and $R:=R_{q,e}$. Then $Gu=u(q)$ on $\{\norm{z-q}_\infty\le e/2\}$ and $Gu=u$ on
$\{\norm{z-q}_\infty\ge e\}$. If $\norm{z-q}_\infty\le\norm{z'-q}_\infty$, then
\begin{align*}
 Gu(z)-Gu(z') =&\chi_q(z')\big(u(z)-u(z')\big)\\
 &\quad +\big(\chi_q(z)-\chi_q(z')\big)\big(u(z)-u(q)\big).
\end{align*}
Since $\chi_q(z)=\chi_q(z')=1$ if $\norm{z-q}_\infty\ge e$, the second term vanishes in this case.
Otherwise, using $\Lip(\chi_q)\le2/e$, we have
\[
 |\chi_q(z)-\chi_q(z')|\,|u(z)-u(q)|
 \le \frac{2}{e}\norm{z-z'}_\infty\,e\Lip(u).
\]
The first term is bounded in modulus by $\Lip(u)\norm{z-z'}_\infty$. Moreover, $Gu(z)$ is a convex
combination of $u(q)$ and $u(z)$, and $Ru(z)=(1-\chi_q(z))(u(q)-u(z))$ vanishes for
$\norm{z-q}_\infty\ge e$. It follows that
\begin{equation}\label{eq:flatten}
 \begin{split}
 \Lip(Gu)\le&3\Lip(u),\quad \Lip(Ru)\le4\Lip(u),\\
 \norm{Gu}_\infty\le&\norm{u}_\infty,\quad
 \norm{Ru}_\infty\le\min\{2\norm{u}_\infty,e\Lip(u)\}.
 \end{split}
\end{equation}
For a subset $A$ of the cube, let $A_e:=\{z\in[-1,1]^I:\operatorname{dist}_\infty(z,A)\le e\}$. Then
\[
 \supp(Gu)\cup\supp(Ru)\subseteq(\supp u)_e,\quad
 \supp(Ru)\subseteq\{z:\norm{z-q}_\infty\le e\}.
\]
Indeed, if $u(z)=0$ and $Gu(z)\ne0$, then $u(q)\ne0$ and $\norm{z-q}_\infty<e$. Also $Ru(z)=0$ when
$\norm{z-q}_\infty\ge e$. The inclusions follow by taking closures.

We next iterate $G_{q,e}$ and $R_{q,e}$, choosing the scales so that the support remains in a
prescribed neighborhood of $\supp f_\gamma$. For $h\in\N$, put
\[
 \cT_h(\gamma):=\{T_l\cdots T_1 f_\gamma:0\le l\le h\},
\]
where the empty composition is the identity and
\[
 T_a\in\{G_{q_a,e_a},R_{q_a,e_a}\},\quad
 q_a\in\mathcal G_{e_a}(I_\gamma)\quad(1\le a\le l).
\]
The scales $e_a$ are negative integer powers of two satisfying
\begin{equation}\label{eq:budget}
              e_1\ge\cdots\ge e_l>0,\quad
                         \sum_{a=1}^l e_a<\frac{\ell_j}{2}.
\end{equation}
Fix a representation $u=T_l\cdots T_1f_\gamma$, and let $e_0:=1$ to include $l=0$. We can append an
operation at any dyadic scale $e$ with
\begin{equation}\label{eq:append-test}
 0<e<\min\left\{e_l,\frac{\ell_j}{2}-\sum_{a=1}^l e_a\right\}.
\end{equation}
The minimum is strictly positive by \eqref{eq:budget}, with the empty sum interpreted as zero if $l=0$.
Hence arbitrarily small dyadic scales are available. For any such $e$ and any $q\in\mathcal
G_e(I_\gamma)$, both $G_{q,e}u$ and $R_{q,e}u$ belong to $\cT_{h+1}(\gamma)$. By \eqref{eq:support},
\eqref{eq:flatten} and $\ell_j\le d_j$, every $u\in\cT_h(\gamma)$ satisfies
\begin{equation}\label{eq:tag}
 \begin{split}
 \norm{u}_\infty\le& 2^h\rho_j,\quad \Lip(u)\le 2\cdot4^h,\\
 x\in\supp u\ \Longrightarrow&
   |x_k|\ge\frac{\ell_j}{2},\quad \norm{\pi_jx-\xi}_\infty\le \frac{5d_j}{2}.
 \end{split}
\end{equation}
Indeed, iterating \eqref{eq:flatten} and applying Lemma~\ref{lem:radial}\textup{(i)} to $f_\gamma$, we obtain
\[
 \norm{u}_\infty\le2^l\norm{f_\gamma}_\infty\le2^h\rho_j,\quad
 \Lip(u)\le4^l\Lip(f_\gamma)\le 2\cdot4^h.
\]
For either choice of $T_a$, the support after the $a$-th operation lies in the closed
$e_a$-neighborhood of the preceding support. By the triangle inequality,
\[
 \supp u\subseteq(\supp f_\gamma)_{\sum_{a=1}^l e_a}
              \subseteq(\supp f_\gamma)_{\frac{\ell_j}{2}}.
\]
To obtain the second assertion in \eqref{eq:tag}, let $x$ belong to the support of $u$ on $B$.
There are $x_n\in B$ with $u(x_n)\ne0$ and $x_n\to x$. Since
$x_n|_{I_\gamma}\to x|_{I_\gamma}$, the point $x|_{I_\gamma}$ belongs to the support of $u$
on the cube. Thus the preceding inclusion applies to $x|_{I_\gamma}$.
By \eqref{eq:support}, we have $|x_k|\ge\ell_j-\ell_j/2$ and
$\norm{\pi_jx-\xi}_\infty\le2d_j+\ell_j/2\le5d_j/2$ on $\supp u$.

We shall also need to restrict the size of the tail of $x$. For $L\in\N$ and $c>0$, put
\[
 \tau_L(x):=\sup_{k>L}|x_k|,\quad
 b_{c,L}(x):=\min\{1,(2-\frac{\tau_L(x)}{c})_+\}.
\]
Since $\tau_L$ is $1$-Lipschitz, both $b_{c,L}$ and $b_{c,L}-1$ have Lipschitz constant at most $1/c$
and supremum norm at most one. As $\tau_L(x)\to0$ for every $x\in B$, we also have
\[
 \supp b_{c,L}\subseteq\{\tau_L\le2c\},\quad
 \supp(b_{c,L}-1)\subseteq\{\tau_L\ge c\},\quad
 \lim_{L\to\infty}b_{c,L}(x)=1.
\]
If $j\le h$, let $\cV_h(\gamma)$ consist of the products $ub$, where $u\in\cT_h(\gamma)$ and
\[
 b=\prod_{\nu=1}^t b_\nu,\quad 0\le t\le h,\quad
 b_\nu\in\{b_{c_\nu,L_\nu},\,b_{c_\nu,L_\nu}-1\}.
\]
The parameters $L_\nu\in\N$ and $c_\nu=2^{-a_\nu}$, with $a_\nu\in\{0,1,\ldots,h\}$, may be chosen
independently for each factor. The empty product is one. For $j>h$, let $\cV_h(\gamma):=\varnothing$.
Since $\norm{b_\nu}_\infty\le1$, we can telescope the product to obtain
\[
 |b(x)-b(y)|
 \le\sum_{\nu=1}^t|b_\nu(x)-b_\nu(y)|
 \le\left(\sum_{\nu=1}^t c_\nu^{-1}\right)\norm{x-y}_\infty.
\]
Using \eqref{eq:tag} and $\rho_j\le1$, we obtain
\begin{align*}
 \Lip(b)\le&\sum_{\nu=1}^t c_\nu^{-1}\le h2^h,\\
 \Lip(ub)\le& \norm{b}_\infty\Lip(u)+\norm{u}_\infty\Lip(b)
                     \le (2+h)4^h.
\end{align*}
As $\supp(ub)\subseteq\supp u$, the support condition in \eqref{eq:tag} holds for both classes. In
particular, the origin belongs to none of these supports, since $\ell_j>0$. Consequently, for each
$\cL\in\{\cT_h,\cV_h:h\in\N\}$, there exists a constant $L_{\cL}<\infty$ such that
\[
 u(0)=0,\quad \Lip(u)\le L_{\cL}
           \quad(\gamma\in\Gamma,\ u\in\cL(\gamma)).
\]

A \emph{test} of class $\cL$ is a function on $B\times P$ of the form
\begin{equation}\label{eq:mask}
      U(x,p):=\omega(p_\gamma)u(x),\quad
      u\in\cL(\gamma),\quad
      \omega:\mathcal A_\gamma\to\{-1,0,1\}.
\end{equation}
We also use $\cL$ to denote the set of all such tests. For $C\in\N$, a finite list $U_1,\ldots,U_l$ of
tests in $\cL$ is \emph{admissible at $C$} if
\begin{equation}\label{eq:admissible}
 \sum_{\nu=1}^l |U_\nu(x,p)-U_\nu(y,p)|
              \le C\norm{x-y}_\infty
                   \quad(x,y\in B,\ p\in P).
\end{equation}
For real scalars $t_\nu$ we have $\sum_\nu|t_\nu|=\max_{\epsilon_\nu=\pm1}\sum_\nu\epsilon_\nu t_\nu$.
Applying this identity to $t_\nu=U_\nu(x,p)-U_\nu(y,p)$, we see that \eqref{eq:admissible} is
equivalent to
\[
 \sup_{p\in P}\max_{\epsilon_\nu=\pm1}
 \Lip\left(\sum_{\nu=1}^l\epsilon_\nu U_\nu(\cdot,p)\right)\le C.
\]

Let $E_0$ be the real vector space generated by the symbols $z(x,p)$, $(x,p)\in B\times P$, subject
only to the relations $z(0,p)=0$. Since $U(0,p)=0$ for every test $U$, we can extend $U$ uniquely to a
linear functional on $E_0$ by setting
\[
 U(z(x,p)):=U(x,p).
\]
Enumerate all triples
\[
 (\cL_a,C_a,q_a)\in
 \{\cT_h,\cV_h:h\in\N\}\times\N\times\{1+\frac{1}{k}:k\in\N\}
 \quad(a\in\N).
\]
For each $a$, the supremum below runs over all finite lists $(U_\nu)_{\nu=1}^l$ in $\cL_a$ admissible
at $C_a$, including the empty list. For $z\in E_0$ we define
\begin{equation}\label{eq:detector-norm}
 \begin{split}
 \sigma_a(z):=&\sup_{(U_\nu)_{\nu=1}^l}
  \left(\sum_{\nu=1}^l |U_\nu(z)|^{q_a}\right)^{\frac{1}{q_a}},
 \quad \alpha_a:=\frac{2^{-a}}{C_a^2},\\
 \norm{z}_E:=&\left(\sum_{a\ge1}\alpha_a\sigma_a(z)^2\right)^{\frac{1}{2}}.
 \end{split}
\end{equation}
By \eqref{eq:admissible} and $\norm{\cdot}_{q_a}\le\norm{\cdot}_1$,
\[
 \sigma_a(z(x,p)-z(y,p))\le C_a\norm{x-y}_\infty,\quad
 \sum_{a\ge1}\alpha_a C_a^2=1.
\]
For $z=\sum_{j=1}^n t_j z(x_j,p^j)$, we take $y=0$ and apply the triangle inequality in each
finite-dimensional $\ell_{q_a}$ space to obtain
\[
 \sigma_a(z)\le C_a\sum_{j=1}^n|t_j|\norm{x_j}_\infty,
 \quad
 \norm{z}_E\le\sum_{j=1}^n|t_j|\norm{x_j}_\infty.
\]
Thus each $\sigma_a$ is finite and, being the supremum of seminorms, is itself a seminorm. Applying
Minkowski's inequality in $\ell_2$ to the sequence $(\sqrt{\alpha_a}\sigma_a(z))_a$, we see that
\eqref{eq:detector-norm} defines a seminorm on $E_0$. Put
\[
 K:=\{z\in E_0:\norm{z}_E=0\},\quad E:=\overline{E_0/K},
 \quad\zeta_p(x):=z(x,p)+K,
\]
where the bar denotes completion. Then
\begin{equation}\label{eq:generator-lipschitz}
 \zeta_p(0)=0,\quad
 \norm{\zeta_p(x)-\zeta_p(y)}_E^2
 \le\sum_{a\ge1}\alpha_a C_a^2\norm{x-y}_\infty^2
 =\norm{x-y}_\infty^2.
\end{equation}

For every list $(U_\nu)_{\nu=1}^l$ in $\cL_a$ admissible at $C_a$,
\[
 \norm{(U_\nu(z))_{\nu=1}^l}_{q_a}\le\sigma_a(z)
      \le\alpha_a^{-\frac{1}{2}}\norm{z}_E \quad(z\in E_0).
\]
Hence the operator $z\mapsto(U_\nu(z))_{\nu=1}^l$ vanishes on $K$ and induces a bounded linear operator
on $E_0/K$, which extends to $E$ with the same bound. For fixed $a$, the functions
$z\mapsto\norm{(U_\nu(z))_{\nu=1}^l}_{q_a}$ are therefore $\alpha_a^{-1/2}$-Lipschitz on $E$, uniformly
over the lists under consideration. As each vanishes at $0$, their supremum at $z\in E$
is at most $\alpha_a^{-1/2}\norm{z}_E$. This supremum has the same Lipschitz bound and
agrees with $\sigma_a$ on $E_0/K$, so it is the unique continuous extension of $\sigma_a$.
By the reverse triangle inequality for each seminorm,
\[
 \sum_a\alpha_a|\sigma_a(z)-\sigma_a(z')|^2
 \le\sum_a\alpha_a\sigma_a(z-z')^2=\norm{z-z'}_E^2
                               \quad(z,z'\in E_0).
\]
The same inequality holds on $E_0/K$. Given $z\in E$, choose $z_n\in E_0/K$ with $z_n\to z$. Applying
this inequality to $z_n$ and $z_m$, we see that the vectors
\[
 d_n:=(\sqrt{\alpha_a}\sigma_a(z_n))_{a\ge1}
\]
form a Cauchy sequence in $\ell_2$. By the continuity of $\sigma_a$, the $a$-th coordinate of its limit is
$\sqrt{\alpha_a}\sigma_a(z)$. Consequently,
\[
 d_n\to(\sqrt{\alpha_a}\sigma_a(z))_{a\ge1}\text{ in }\ell_2,\quad
 \left(\sum_a\alpha_a\sigma_a(z)^2\right)^{\frac{1}{2}}
 =\lim_n\norm{d_n}_2=\norm{z}_E.
\]
Thus \eqref{eq:detector-norm} holds throughout $E$.

For each class $\cL$, choose $a$ with $\cL_a=\cL$ and $C_a\ge L_{\cL}$. By \eqref{eq:mask} and
$|\omega|\le1$, every one-term list in $\cL$ is admissible at $C_a$. Hence
\begin{equation}\label{eq:test-dual-bound}
 K_{\cL}:=\sup_{U\in\cL}\norm{U}_{E^*}\le\alpha_a^{-\frac{1}{2}}.
\end{equation}
In particular,
\begin{equation}\label{eq:test-convergence}
 \left.
 \begin{array}{l}
 U_n,U\in\cL\\
 U_n(x,p)\to U(x,p)\quad((x,p)\in B\times P)
 \end{array}
 \right\}
 \ \Longrightarrow\ U_n(z)\to U(z)\quad(z\in E).
\end{equation}
Indeed, for any finite linear combination $v$ of generators,
\[
 |(U_n-U)(z)|\le |(U_n-U)(v)|+2K_{\cL}\norm{z-v}_E.
\]
The first term on the right tends to zero by pointwise convergence on the generators. Thus the limit
superior of the left-hand side is at most $2K_{\cL}\norm{z-v}_E$, which can be made arbitrarily small
since the linear span of the generators is dense in $E$.

To prove separability we show that, for fixed $x$, the map $p\mapsto\zeta_p(x)$ is continuous for the
product topology on $P$.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:separable}
The space $E$ is separable.
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
Fix $x\in B$ and let $p^n\to p$ coordinatewise in $P$. Given $h\in\N$, $\cL\in\{\cT_h,\cV_h\}$ and
$\eta>0$, we have, by \eqref{eq:tag},
\[
 \{\gamma:\sup_{u\in\cL(\gamma)\cup\{0\}}|u(x)|\ge\eta\}
 \subseteq\{(k,j,\xi):2^h\rho_j\ge\eta,\ |x_k|\ge\frac{\ell_j}{2}\}.
\]
Since $\rho_j\to0$, only finitely many $j$ occur on the right. For each such $j$, the set of possible
$k$ is finite as $x\in c_0$, and $\Xi_j$ is finite. Since the factors of $P$ are discrete,
$p^n_\gamma=p_\gamma$ simultaneously for all these labels when $n$ is sufficiently large.
For every other label, a test $U$ of the form \eqref{eq:mask} satisfies
\[
 |U(x,p^n)-U(x,p)|=|\omega(p^n_\gamma)-\omega(p_\gamma)|\,|u(x)|\le 2\eta.
\]
Since $\eta>0$ was arbitrary, it follows for each fixed class that
\[
       \eta_{a,n}:=\sup_{U\in\cL_a}|U(x,p^n)-U(x,p)|\to0
                \quad(a\in\N).
\]
Fix $a$ and let $(U_\nu)$ be any list in $\cL_a$ admissible at $C_a$. To pass from
single tests to lists of arbitrary length, put
$t_\nu:=|U_\nu(x,p^n)-U_\nu(x,p)|$. Since $t_\nu\le\eta_{a,n}$ and
$U_\nu(0,p^n)=U_\nu(0,p)=0$, we have
\begin{align*}
 \sum_\nu t_\nu&\le \sum_\nu|U_\nu(x,p^n)|+\sum_\nu|U_\nu(x,p)|
                  \byeq{eq:admissible}{\le}2C_a\norm{x}_\infty,\\
 \sum_\nu t_\nu^{q_a}&\le \eta_{a,n}^{q_a-1}\sum_\nu t_\nu
       \le 2C_a\norm{x}_\infty\,\eta_{a,n}^{q_a-1}.
\end{align*}
Since $q_a>1$, the second bound tends to zero uniformly over all admissible lists for this $a$.
The first bound also gives $\norm{(t_\nu)_\nu}_{q_a}\le\sum_\nu t_\nu\le2C_a\norm{x}_\infty$.
Put $z_n=\zeta_{p^n}(x)-\zeta_p(x)$. Taking suprema over the lists gives
\[
  \sigma_a(z_n)\to0,\quad
  \alpha_a\sigma_a(z_n)^2\le4\alpha_a C_a^2\norm{x}_\infty^2
                             =4\cdot2^{-a}\norm{x}_\infty^2.
\]
The majorant $4\cdot2^{-a}\norm{x}_\infty^2$ is summable in $a$ and
independent of $n$. Hence, by the dominated convergence theorem,
we may pass to the limit as $n\to\infty$ under the sum over $a$. We obtain
\[
 \norm{z_n}_E^2\byeq{eq:detector-norm}{=}\sum_{a\ge1}\alpha_a\sigma_a(z_n)^2\to0.
\]
If also $x_n\to x$ in $B$, then
\begin{align*}
 \norm{\zeta_{p^n}(x_n)-\zeta_p(x)}_E
 &\le\norm{\zeta_{p^n}(x_n)-\zeta_{p^n}(x)}_E+\norm{z_n}_E\\
 &\byeq{eq:generator-lipschitz}{\le}\norm{x_n-x}_\infty+\norm{z_n}_E\to0.
\end{align*}
Enumerate $\Gamma=\{\gamma_1,\gamma_2,\ldots\}$. The product topology on $P$ is induced by the metric
\[
 d_P(p,p'):=\sum_{n\ge1}2^{-n}\ind_{\{p_{\gamma_n}\ne p'_{\gamma_n}\}}.
\]
Indeed, agreement on the first $n$ coordinates implies $d_P(p,p')\le 2^{-n}$, and $d_P(p,p')<2^{-n}$
implies such agreement. The selections with only finitely many nonzero blocks form a countable dense
subset of $P$, since every $\mathcal A_\gamma$ is countable and contains $0$. Since $B\times P$
is metrizable, the joint sequential continuity proved above gives continuity of
$(x,p)\mapsto\zeta_p(x)$. Its image is separable because $B$ and $P$ are separable,
and has dense linear span in $E$ by construction. The rational linear span of a countable dense subset of the
image is therefore countable and dense in $E$.
This completes the proof of Lemma~\ref{lem:separable}.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Lipschitz liftings}\label{sec:liftings}

For $w=(D,n)\in\Omega_m$, only the labels in $D$ contribute to
$(J_pf(x))(w)$. We use this fact to recover $J_pf(x)$ from $\zeta_p(x)$
by a bounded linear operator independent of $p$.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:read}
With the above notation, the following assertions hold.
\begin{enumerate}
\item[\textup{(i)}] There exists a bounded linear operator $Q:E\to c_0(\Omega_m)$ such that
\begin{equation}\label{eq:read}
                   Q\zeta_p(x)=J_pf(x)\quad(x\in B,\ p\in P).
\end{equation}
\item[\textup{(ii)}] For the same operator $Q$ and every $p\in P$, the map $V_p:=\widetilde{\zeta_p}$ satisfies
\[
 QV_p=J_pg,\quad \Lip(V_p)\le3.
\]
\end{enumerate}
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
Fix $w=(D,n)\in\Omega_m$. For each $\gamma\in D$, the function
$\omega(d):=d(w)$ on $\mathcal A_\gamma$ takes its values in $\{-1,0,1\}$.
Since $f_\gamma\in\cT_1(\gamma)$ by the convention on empty compositions, this choice
of $\omega$ in \eqref{eq:mask} gives a test $U_{\gamma,w}\in\cT_1$. In particular,
\[
 U_{\gamma,w}(x,p):=p_\gamma(w)f_\gamma(x),\quad
  \norm{U_{\gamma,w}}_{E^*}\byeq{eq:test-dual-bound}{\le} K_{\cT_1}.
\]
For $z\in E$, define $(Qz)(w):=\sum_{\gamma\in D} U_{\gamma,w}(z)$. Since $|D|\le m$,
\[
 |(Qz)(w)|\le\sum_{\gamma\in D}\norm{U_{\gamma,w}}_{E^*}\norm{z}_E
 \le |D|K_{\cT_1}\norm{z}_E\le mK_{\cT_1}\norm{z}_E.
\]
Thus $Q:E\to\ell_\infty(\Omega_m)$ is a bounded linear operator with $\norm{Q}\le mK_{\cT_1}$.
To show that $Q$ takes its values in $c_0(\Omega_m)$, fix a generator $\zeta_p(x)$.
Since $p_\gamma(w)=0$ for $\gamma\notin D$, we obtain
\begin{align*}
 (Q\zeta_p(x))(w)&=\sum_{\gamma\in D} U_{\gamma,w}(x,p)
                =\sum_{\gamma\in D}p_\gamma(w)f_\gamma(x)\\
 &=\sum_{\gamma\in\Gamma}f_\gamma(x)p_\gamma(w)
   \byeq{eq:program}{=}(J_pf(x))(w).
\end{align*}
Since $f(x)\in c_0(\Gamma)$ and $J_p:c_0(\Gamma)\to c_0(\Omega_m)$ by
\eqref{eq:program}, we have $Q\zeta_p(x)\in c_0(\Omega_m)$. The generators have
dense linear span in $E$ and $c_0(\Omega_m)$ is closed in $\ell_\infty(\Omega_m)$. Hence
$Q(E)\subseteq c_0(\Omega_m)$, proving \textup{(i)}.

For \textup{(ii)}, keep this operator $Q$ fixed and let $p\in P$. If $x\ne0$, put
$x'=x/\norm{x}_\infty$. By the definition of the homogeneous extension and the linearity of
$Q$ and $J_p$,
\[
 QV_p(x)=\norm{x}_\infty\,Q\zeta_p(x')
 \byeq{eq:read}{=}\norm{x}_\infty\,J_pf(x')=J_pg(x).
\]
Both sides vanish at $0$. By \eqref{eq:generator-lipschitz}, $\zeta_p(0)=0$ and $\Lip(\zeta_p)\le1$.
Lemma~\ref{lem:radial}\textup{(iii)} therefore gives $\Lip(V_p)\le3$ for every $p\in P$.
This completes the proof of Lemma~\ref{lem:read}.
\end{proof}

We can also interpret \eqref{eq:read} as a factorization on the Lipschitz-free space over $B$ with base
point $0$. Recall from \cite[Fact~2.1(1), (3) and Remark~2.2]{Meg} that
\[
 \Lip_0(B):=\{u:B\to\R:u(0)=0,\ \Lip(u)<\infty\},\quad
 \norm{u}_{\Lip_0(B)}:=\Lip(u),
\]
and
\[
 \delta_x(u):=u(x),\quad
 \mathcal F(B):=\spancl\{\delta_x:x\in B\}\subseteq\Lip_0(B)^*.
\]
Here $\norm{\delta_x-\delta_y}=\norm{x-y}_\infty$. Let $Y$ be a Banach space and $T:B\to Y$ a Lipschitz
map with $T(0)=0$. By the universal property of the Lipschitz-free
space $\mathcal F(B)$ \cite[Fact~2.1(4)]{Meg}, there is a unique bounded
linear operator
\[
 \widehat T:\mathcal F(B)\to Y,\quad
 \widehat T\delta_x=T(x),\quad \norm{\widehat T}=\Lip(T).
\]
We apply this to $\zeta_p$ and $f$, both of which vanish at $0$. By \eqref{eq:generator-lipschitz} and
Lemma~\ref{lem:radial}\textup{(i)},
\[
 \Lip(\zeta_p)\le1,\quad
 \norm{f(x)-f(y)}_\infty
 =\sup_\gamma|f_\gamma(x)-f_\gamma(y)|
 \le2\norm{x-y}_\infty.
\]
Denote the corresponding linearizations by $S_p:=\widehat{\zeta_p}:\mathcal F(B)\to E$ and $\widehat
f:\mathcal F(B)\to c_0(\Gamma)$, respectively. For $x\in B$, it follows from \eqref{eq:read} that
\[
 QS_p\delta_x=Q\zeta_p(x)=J_pf(x)=J_p\widehat f\delta_x.
\]
Since the vectors $\delta_x$ have dense linear span, we have
\[
       QS_p=J_p\widehat f,\quad \norm{S_p}\le1,\quad
       \norm{\widehat f}\le2 \quad(p\in P).
\]

\Needspace{9\baselineskip}
\section{Excluding linear copies of \texorpdfstring{\ensuremath{c_0}}{c0}}\label{sec:no-c0}

We next show that the spaces $E(m,\lambda)$ constructed in
Section~\ref{sec:lifts} contain no linear copy of $c_0$. In view of
\eqref{eq:wuc}, it suffices to prove that every sequence in $E(m,\lambda)$
whose finite signed sums are uniformly bounded converges to zero in norm.

We adapt the argument of \cite[Lemmas~7.1--7.4 and Propositions~7.5--7.6]{OAI}
to the tests in \eqref{eq:mask}. Even when the label $\gamma$ and the
function $u$ are fixed, the coefficient $\omega_i(p_\gamma)$ may vary
with $i$. Lemma~\ref{lem:options} gives the uniform estimate needed in
this case.

Throughout this section, fix $m\in\N$ and $\lambda\ge10$, and let $E:=E(m,\lambda)$. In
Lemmas~\ref{lem:detect}, \ref{lem:options}, \ref{lem:tails}, \ref{lem:distinct-labels}
and~\ref{lem:fixed-label}, assume that $(z_i)\subset E$ satisfies \eqref{eq:wuc} with constant $M$.
Every subsequence satisfies the same conditions with the same $M$.

By the next lemma, some subsequence admits tests in a single class
whose values on the corresponding terms are bounded away from zero.
The second part of the lemma shows that the finite sublists of these
tests cannot all be admissible at the same constant.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:detect}
The following two assertions hold.
\begin{enumerate}
\item[\textup{(i)}] There exist a subsequence $(z_{i_k})$, a class $\cL$, and tests $U_k\in\cL$ such that
\[
                    \inf_k|U_k(z_{i_k})|>0.
\]
\item[\textup{(ii)}] Let $\cL$ be any class and suppose that every finite sublist of a sequence
$(U_i)\subseteq\cL$ is admissible at the same $C\in\N$. Then the index $a$ with
$(\cL_a,C_a,q_a)=(\cL,C,2)$ satisfies
\[
             \sum_{i,j\ge1}|U_i(z_j)|^2\le \frac{M^2}{\alpha_a}.
\]
In particular, $\sum_i|U_i(z_i)|^2<\infty$.
\end{enumerate}
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
\textup{(i)} For $s_a:=\sqrt{\alpha_a}\sigma_a$, we have
\[
 \sum_{a\ge1}s_a(z)^2
 =\sum_{a\ge1}\alpha_a\sigma_a(z)^2
 \byeq{eq:detector-norm}{=}\norm{z}_E^2\quad(z\in E).
\]
By Lemma~\ref{lem:square}, $\limsup_i\sigma_a(z_i)>0$ for some $a$.
Fix such an $a$. Passing to a subsequence and relabeling, we may assume that
$\sigma_a(z_i)>c$ for some $c>0$ and all $i$. For each $i$, the definition of $\sigma_a$
gives a list $(U_{i,\nu})_{\nu=1}^{l_i}$ in $\cL_a$, admissible at $C_a$, such that
\[
 v_i:=(U_{i,\nu}(z_i))_{\nu=1}^{l_i},\quad
 \norm{v_i}_{q_a}>c.
\]
We need a lower bound for $\norm{v_i}_\infty$ independent of $i$.
Since the lengths $l_i$ need not be bounded, the estimate
$\norm{v_i}_\infty>c\,l_i^{-1/q_a}$ alone does not suffice.
We therefore bound $\norm{v_i}_{q_b}$ for a suitable $q_b<q_a$. Write
$q_a=1+1/k$ and choose $b$ such that
\[
 (\cL_b,C_b,q_b)=(\cL_a,C_a,1+\frac{1}{k+1}).
\]
Then $1<q_b<q_a$. Since $\cL_b=\cL_a$, $C_b=C_a$ and \eqref{eq:admissible} is independent
of the exponent, the same list is admissible in the definition of $\sigma_b(z_i)$. Hence
\[
 \norm{v_i}_{q_b}\le \sigma_b(z_i)
 \byeq{eq:detector-norm}{\le} \alpha_b^{-1/2}\norm{z_i}_E
 \byeq{eq:wuc}{\le} M\alpha_b^{-1/2}.
\]
For each $i$ we therefore have
\begin{align*}
 c^{q_a}<\norm{v_i}_{q_a}^{q_a}
 &=\sum_{\nu=1}^{l_i}|v_i(\nu)|^{q_a-q_b}|v_i(\nu)|^{q_b}\\
 &\le \norm{v_i}_\infty^{q_a-q_b}\norm{v_i}_{q_b}^{q_b}
 \le \norm{v_i}_\infty^{q_a-q_b}(M\alpha_b^{-1/2})^{q_b}.
\end{align*}
Choose $\nu_i$ with $|v_i(\nu_i)|=\norm{v_i}_\infty$ and put $U_i:=U_{i,\nu_i}$.
Solving the last inequality for $\norm{v_i}_\infty$ gives a bound independent of $l_i$, namely,
\[
 |U_i(z_i)|=\norm{v_i}_\infty
 \ge\big[c^{q_a}(\frac{\sqrt{\alpha_b}}{M})^{q_b}\big]^{\frac{1}{q_a-q_b}}>0.
\]

\textup{(ii)} Return to the original sequence $(z_i)$ and choose $a$ so that
$(\cL_a,C_a,q_a)=(\cL,C,2)$. For any finite set $A\subset\N$, put
\[
 Z_A:=\sum_{j\in A}\epsilon_jz_j,
\]
where the $\epsilon_j$ are independent symmetric signs. For each choice of signs we have
$\norm{Z_A}_E\le M$ by \eqref{eq:wuc}. Since $(U_i)_{i\in A}$ is admissible at $C$ and $q_a=2$,
\begin{align*}
 M^2\ge\mathbb E\norm{Z_A}_E^2
 &\byeq{eq:detector-norm}{\ge}\alpha_a\mathbb E\sigma_a(Z_A)^2
 \ge\alpha_a\sum_{i\in A}\mathbb E|U_i(Z_A)|^2\\
 &=\alpha_a\sum_{i\in A}\sum_{j,k\in A}
      \mathbb E(\epsilon_j\epsilon_k)U_i(z_j)U_i(z_k)\\
 &=\alpha_a\sum_{i,j\in A}|U_i(z_j)|^2,
\end{align*}
where the last equality follows from $\mathbb E(\epsilon_j\epsilon_k)=\delta_{jk}$.
Taking $A=\{1,\ldots,n\}$ and letting $n\to\infty$, we conclude that
\[
 \sum_{i\ge1}|U_i(z_i)|^2
 \le\sum_{i,j\ge1}|U_i(z_j)|^2
 =\lim_{n\to\infty}\sum_{i,j=1}^n|U_i(z_j)|^2
 \le \frac{M^2}{\alpha_a}.
\]
This completes the proof of Lemma~\ref{lem:detect}.
\end{proof}

For a fixed label $\gamma$ and a fixed function $u$, weak convergence
gives $U_\omega(z_i)\to0$ for each $\omega$. We need this convergence
to be uniform in $\omega$.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:options}
Fix a class $\cL$, a label $\gamma\in\Gamma$, and a function $u\in\cL(\gamma)$. For each
$\omega:\mathcal A_\gamma\to\{-1,0,1\}$, let
\[
 U_\omega(x,p):=\omega(p_\gamma)u(x).
\]
Then
\[
       \sup_{\omega:\mathcal A_\gamma\to\{-1,0,1\}}
                        |U_\omega(z_i)|\to0.
\]
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
For every $d\in\mathcal A_\gamma$, put $W_d:=U_{\ind_{\{d\}}}$. If $\omega$ is finitely
supported, then by \eqref{eq:mask} we have
\[
 U_\omega=\sum_{d\in\mathcal A_\gamma}\omega(d)W_d
\]
on the generators. Both sides are continuous linear functionals on $E$.
Since the generators have dense linear span in $E$, the identity holds
on all of $E$. Fix $z\in E$ and a finite set
$A\subseteq\mathcal A_\gamma$. Taking $\omega(d)=\ind_A(d)\sgn(W_d(z))$, where $\sgn(0)=0$, gives
\[
 \sum_{d\in A}|W_d(z)|=U_\omega(z)
 \le\norm{U_\omega}_{E^*}\norm{z}_E
 \byeq{eq:test-dual-bound}{\le} K_{\cL}\norm{z}_E.
\]
Taking the supremum over all finite $A$ shows that $(W_d(z))_d\in\ell_1(\mathcal A_\gamma)$.
The linearity of each $W_d$ now gives a bounded linear map
\[
 S:E\to\ell_1(\mathcal A_\gamma),\quad Sz:=(W_d(z))_d,\quad \norm{S}\le K_{\cL}.
\]
For any $\omega:\mathcal A_\gamma\to\{-1,0,1\}$, the series $\sum_d\omega(d)W_d(z)$ converges
absolutely. On the generators,
\[
 \langle\omega,S\zeta_p(x)\rangle
 =\sum_d\omega(d)\ind_{\{p_\gamma=d\}}u(x)
 =\omega(p_\gamma)u(x)\byeq{eq:mask}{=}U_\omega(\zeta_p(x)).
\]
The functional $z\mapsto\langle\omega,Sz\rangle$ on $E$ has norm at most
$\norm{\omega}_\infty\norm{S}$. Also, $U_\omega\in E^*$ by \eqref{eq:test-dual-bound}.
The preceding computation shows that these two functionals agree on each generator.
Since the generators have dense linear span in $E$, we have
\[
 U_\omega(z)=\langle\omega,Sz\rangle\quad(z\in E).
\]
In particular, $|U_\omega(z)|\le\norm{Sz}_1$ for every $\omega$, and equality holds for
$\omega(d)=\sgn(W_d(z))$. Thus
\[
 \sup_\omega|U_\omega(z)|=\sum_{d\in\mathcal A_\gamma}|W_d(z)|=\norm{Sz}_1.
\]
It remains to prove that $\norm{Sz_i}_1\to0$. To use the Schur
property of $\ell_1(\mathcal A_\gamma)$, we first verify that
$z_i\rightharpoonup0$ in $E$. Fix $\varphi\in E^*$. For each finite $A\subset\N$,
choose $\epsilon_i=\pm1$ so that $\epsilon_i\varphi(z_i)=|\varphi(z_i)|$. Then
\[
 \sum_{i\in A}|\varphi(z_i)|
 =\varphi\Big(\sum_{i\in A}\epsilon_i z_i\Big)
 \le\norm{\varphi}\Big\|\sum_{i\in A}\epsilon_i z_i\Big\|_E
 \byeq{eq:wuc}{\le} M\norm{\varphi}.
\]
It follows that $\sum_i|\varphi(z_i)|<\infty$, and hence $z_i\rightharpoonup0$.
Since $S$ is bounded and linear,
\[
 \langle a,Sz_i\rangle=(S^*a)(z_i)\to0
 \quad(a\in\ell_\infty(\mathcal A_\gamma)).
\]
As $\mathcal A_\gamma$ is countable, the Schur property of $\ell_1$
\cite[Section~1]{KS} applied to the weakly null sequence $(Sz_i)$ gives
\[
       \sup_\omega|U_\omega(z_i)|=\norm{Sz_i}_1\to0.
\]
This completes the proof of Lemma~\ref{lem:options}.
\end{proof}

In order to apply Lemma~\ref{lem:detect}\textup{(ii)}, we give two sufficient conditions on the
supports of the functions for their finite signed sums to have uniformly bounded Lipschitz constants.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:local}
Let $w_i:B\to\R$ be Lipschitz functions with $\sup_i\Lip(w_i)\le L$. For a finite subset $A\subset\N$
and signs $\epsilon_i\in\{-1,1\}$, let
\[
 W:=\sum_{i\in A}\epsilon_iw_i.
\]
\begin{enumerate}
\item[\textup{(i)}] If the supports of the $w_i$ are pairwise disjoint, then
\[
 \Lip(W)\le L.
\]
\item[\textup{(ii)}] Suppose $w_i=u_i b_i$, where $u_i,b_i$ are Lipschitz. If there are relatively open
sets $O_i\subseteq B$ and constants $c_i$ such that
\[
  \bigcup_{l>i}\supp u_l\subseteq O_i,\quad u_i|_{O_i}=c_i,
  \quad \sum_i|c_i|\Lip(b_i)<\infty,
\]
then
\[
 \Lip(W)\le L+\sum_i|c_i|\Lip(b_i).
\]
\end{enumerate}
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
\textup{(i)} Fix $x\in B$. Since $A$ is finite and the supports are closed in $B$,
\[
 V_x:=B\setminus\bigcup_{\substack{i\in A\\ x\notin\supp w_i}}\supp w_i
\]
is a relatively open neighborhood of $x$. Pairwise disjointness implies that at most
one $i\in A$ satisfies $x\in\supp w_i$. Thus $W|_{V_x}$ is either zero or equal to
$\epsilon_i w_i|_{V_x}$ for this $i$. In either case $\Lip(W|_{V_x})\le L$.

\textup{(ii)} Fix $x\in\bigcup_{i\in A}\supp u_i$ and put $k:=\max\{i\in A:x\in\supp u_i\}$. Then the set
\[
 V_x:=\bigcap_{\substack{i\in A\\i<k}} O_i
       \ \cap\
       \bigcap_{\substack{i\in A\\i>k}}(B\setminus\supp u_i)
\]
is a relatively open neighborhood of $x$. Indeed, $x\in\supp u_k\subseteq O_i$ for $i<k$, while
$x\notin\supp u_i$ for $i\in A$ with $i>k$. Thus on $V_x$, $u_i=c_i$ for $i\in A$ with
$i<k$, and $u_i=0$ for $i\in A$ with $i>k$. It follows that
\begin{align*}
 W|_{V_x}&=\epsilon_k w_k|_{V_x}
        +\sum_{\substack{i\in A\\i<k}}\epsilon_i c_i b_i|_{V_x},\\
 \Lip(W|_{V_x})&\le\Lip(w_k)+\sum_{\substack{i\in A\\i<k}}|c_i|\Lip(b_i)
 \le L+\sum_{i<k}|c_i|\Lip(b_i).
\end{align*}
Outside $\bigcup_{i\in A}\supp u_i$, the function $W$ vanishes locally.

Let $L_0=L$ in \textup{(i)} and
$L_0=L+\sum_i|c_i|\Lip(b_i)$ in \textup{(ii)}. In both cases each
$x\in B$ has a relatively open neighborhood on which $W$ is
$L_0$-Lipschitz. To obtain the estimate on all of $B$, fix $x,y\in B$.
By the convexity of $B$, $[x,y]\subset B$. Applying the Lebesgue number lemma to the cover of
this compact segment by the above neighborhoods, choose successive points $x=x_0,\ldots,x_n=y$ such
that each $[x_{\nu-1},x_\nu]$ lies in one of these neighborhoods. Since the $x_\nu$
occur in order on $[x,y]$, the local estimates give
\postdisplaypenalty=10000
\begin{align*}
 |W(x)-W(y)|&\le \sum_{\nu=1}^n|W(x_\nu)-W(x_{\nu-1})|\\
 &\le L_0\sum_{\nu=1}^n\norm{x_\nu-x_{\nu-1}}_\infty
 =L_0\norm{x-y}_\infty.
\end{align*}
This completes the proof of Lemma~\ref{lem:local}.
\end{proof}

Now consider tests $U_i(x,p):=\omega_i(p_{\gamma_i})w_i(x)$ in a single class. Suppose the functions
$w_i$ satisfy either part of Lemma~\ref{lem:local}, and let $L_0$ denote the resulting bound on the
Lipschitz constants of their finite signed sums. For finite $A\subset\N$ and $p\in P$, let $A_p:=\{i\in
A:\omega_i(p_{\gamma_i})\ne0\}$. Then
\[
 \sum_{i\in A}\epsilon_iU_i(\cdot,p)
 =\sum_{i\in A_p}\epsilon'_i w_i,\quad
 \epsilon'_i:=\epsilon_i\omega_i(p_{\gamma_i})\in\{-1,1\}\quad(i\in A_p).
\]
For fixed $p$, the nonzero coefficients merely change the signs in the sum. Since the bound $L_0$ holds
for all subsets and all choices of signs, we obtain
\[
 \sup_{p\in P}\max_{\epsilon_i=\pm1}
 \Lip\left(\sum_{i\in A}\epsilon_i U_i(\cdot,p)\right)\le L_0
                        \quad(A\subset\N\text{ finite}).
\]
Thus every finite sublist is admissible at any integer $C\ge L_0$.

We first consider tests whose supports require a coordinate of modulus bounded away from zero beyond an
index tending to infinity. By multiplying the functions by suitable cutoffs, we shall obtain a
subsequence of modified tests with pairwise disjoint supports.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:tails}
Fix $h\in\N$ and $\cL\in\{\cT_h,\cV_h\}$. For each $i$, let
\[
 \gamma_i=(k_i,j_i,\xi_i),\quad
 w_i\in\cL(\gamma_i),\quad
 U_i(x,p):=\omega_i(p_{\gamma_i})w_i(x)
\]
with $\omega_i$ as in \eqref{eq:mask}. If some $c_*>0$ and integers $L_i\in\N$ satisfy
\[
 \sup_i j_i<\infty,\quad L_i\to\infty,\quad
 \supp w_i\subseteq\{x\in B:\tau_{L_i}(x)\ge c_*\},
\]
then
\[
 U_i(z_i)\to0.
\]
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
Suppose, to the contrary, that $U_i(z_i)$ does not tend to zero. Passing to a subsequence, we may
assume that $|U_i(z_i)|\ge\delta$ for some $\delta>0$ and every $i$. Choose $a\in\N$ sufficiently large
and put
\[
 c:=2^{-a},\quad 2c<c_*,\quad H:=\max\{h+1,a,\sup_i j_i\}.
\]
For $N\in\N$, define
\[
 U_{i,N}(x,p):=\omega_i(p_{\gamma_i})w_i(x)b_{c,N}(x).
\]
We have $U_{i,N},U_i\in\cV_H$. Indeed, $j_i\le H$ and the product defining $w_i b_{c,N}$ contains at
most $h+1\le H$ tail factors, all of whose exponents are at most $H$. This also covers the case
$w_i\in\cT_h(\gamma_i)$, in which the original product is empty. Fix $i$. Since
$b_{c,N}(x)\to1$ for every $x\in B$, we have $U_{i,N}(x,p)\to U_i(x,p)$ for all
$(x,p)\in B\times P$. In particular,
\[
 \lim_{N\to\infty}U_{i,N}(z_i)\byeq{eq:test-convergence}{=}U_i(z_i).
\]
In fact, given $v=\sum_{\nu=1}^d a_\nu\zeta_{p_\nu}(x_\nu)$, choose $N_0$ so large that
$\max_{\nu\le d}\tau_{N_0}(x_\nu)\le c$. Then $b_{c,N}(x_\nu)=1$ for $N\ge N_0$ and all $\nu$. Hence
\begin{align*}
 (U_{i,N}-U_i)(v)&=0,\\
 |(U_{i,N}-U_i)(z_i)|&=|(U_{i,N}-U_i)(z_i-v)|
 \byeq{eq:test-dual-bound}{\le}2K_{\cV_H}\norm{z_i-v}_E\quad(N\ge N_0).
\end{align*}
For fixed $i$, we can first approximate $z_i$ by $v$ and then choose $N_0$ for this $v$.

We now choose the cutoffs so that the modified tests retain a
uniform lower bound and the functions $w_{i_k}b_{c,N_k}$ have disjoint
supports. Set $i_1=1$. Having chosen $i_k$, use the convergence
$U_{i_k,N}(z_{i_k})\to U_{i_k}(z_{i_k})$ to choose $N_k$ larger than
all previously chosen $N_j$ and so large that $|(U_{i_k,N_k}-U_{i_k})(z_{i_k})|<\delta/2$.
Since $|U_{i_k}(z_{i_k})|\ge\delta$, the triangle inequality gives the
first estimate below. With $N_k$ fixed, use $L_i\to\infty$ to
choose $i_{k+1}>i_k$ such that $L_i>N_k$ for all $i\ge i_{k+1}$. Thus
\[
 |U_{i_k,N_k}(z_{i_k})|\ge\frac{\delta}{2},\quad
 L_i>N_k\quad(i\ge i_{k+1}).
\]
For $l>k$ we have $L_{i_l}>N_k$, so that $\tau_{L_{i_l}}\le\tau_{N_k}$. Consequently,
\begin{align*}
 \supp(w_{i_k}b_{c,N_k})\subseteq&\{\tau_{N_k}\le 2c\},\\
 \supp(w_{i_l}b_{c,N_l})\subseteq&\{\tau_{L_{i_l}}\ge c_*\}
                              \subseteq\{\tau_{N_k}\ge c_*\}.
\end{align*}
Since $2c<c_*$, the supports are pairwise disjoint. Each product belongs to $\cV_H$
and hence has Lipschitz constant at most $L_{\cV_H}$. For each $p\in P$ the coefficients
$\omega_{i_k}(p_{\gamma_{i_k}})$ are $0$ or $\pm1$. By Lemma~\ref{lem:local}\textup{(i)}
and \eqref{eq:admissible}, every finite sublist of $(U_{i_k,N_k})_k$ is admissible at
any integer $C\ge L_{\cV_H}$. Applying Lemma~\ref{lem:detect}\textup{(ii)}
to $(z_{i_k})_k$ and using $|U_{i_k,N_k}(z_{i_k})|\ge\delta/2$ for each $k$,
we obtain
\[
 \frac{n\delta^2}{4}\le\sum_{k=1}^n|U_{i_k,N_k}(z_{i_k})|^2
 \le\sum_{k\ge1}|U_{i_k,N_k}(z_{i_k})|^2<\infty
 \quad(n\in\N),
\]
which is impossible as $n\to\infty$.
This completes the proof of Lemma~\ref{lem:tails}.
\end{proof}

We now treat separately the cases of pairwise distinct labels and of a fixed label. In
Lemmas~\ref{lem:distinct-labels} and~\ref{lem:fixed-label}, fix $h\in\N$ and $\cL\in\{\cT_h,\cV_h\}$.
For each $i$, write
\begin{equation}\label{eq:branch-tests}
 \begin{split}
 \gamma_i=&(k_i,j_i,\xi_i),\quad w_i\in\cL(\gamma_i),\\
 U_i(x,p):=&\omega_i(p_{\gamma_i})w_i(x),\quad
 \omega_i:\mathcal A_{\gamma_i}\to\{-1,0,1\}.
 \end{split}
\end{equation}
In both proofs the coefficient functions $\omega_i$ will remain unchanged. Suppose that
$|U_i(z_i)|\ge\delta>0$ for every $i$. It suffices to find a subsequence $(z_{i_k})$ and tests $V_k$
belonging to a single class such that
\begin{equation}\label{eq:branch-criterion}
 \begin{split}
 \inf_k|V_k(z_{i_k})|>&0,\\
 \sup_{\substack{A\subset\N\text{ finite}\\p\in P,\ \epsilon_k=\pm1}}
 \Lip\left(\sum_{k\in A}\epsilon_k V_k(\cdot,p)\right)<&\infty.
 \end{split}
\end{equation}
Indeed, by \eqref{eq:admissible} the second estimate makes every finite sublist admissible at a common
integer $C$. Lemma~\ref{lem:detect}\textup{(ii)} would then imply $\sum_k|V_k(z_{i_k})|^2<\infty$,
contrary to the first estimate.

We begin with the case of pairwise distinct labels. If $j_i\to\infty$, we shall use the restrictions on
the first $j_i$ coordinates to control the supports on any prescribed finite set of coordinates.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:distinct-labels}
Suppose that $(z_i)$ satisfies \eqref{eq:wuc} and the labels in \eqref{eq:branch-tests} are pairwise distinct. Then
\[
 \inf_i|U_i(z_i)|=0.
\]
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
\textbf{Step}~\textit{1.} Suppose, to the contrary, that $|U_i(z_i)|\ge\delta>0$ for every $i$.
Then $j_i\to\infty$. Indeed, otherwise we may pass to a subsequence with $j_i=j$ for all $i$.
For each $n$, there are at most $n|\Xi_j|$ labels at level $j$ with $k_i\le n$. Since the
labels are pairwise distinct, $k_i\to\infty$. Discarding the finitely many indices with $k_i=1$,
we have
\[
 \supp w_i\byeq{eq:tag}{\subseteq}\{|x_{k_i}|\ge\frac{\ell_j}{2}\}
                \subseteq\{\tau_{k_i-1}\ge\frac{\ell_j}{2}\}.
\]
Taking $L_i=k_i-1$ and $c_*=\ell_j/2$ in Lemma~\ref{lem:tails} gives $U_i(z_i)\to0$,
contrary to our assumption.

Hence $j_i\to\infty$. Since $\cV_h(\gamma_i)=\varnothing$ for $j_i>h$, necessarily $\cL=\cT_h$. Extend
each $\xi_i$ by zeros. Starting with $A_0=\N$, use the compactness of $[-1,1]$ to choose successively
infinite subsets $A_n\subseteq A_{n-1}$ along which $\xi_i(n)$ converges. Choose $i_l\in A_l$ with
$i_l>i_{l-1}$ for $l\ge2$. For each fixed $n$, $i_l\in A_n$ whenever $l\ge n$. Thus, relabeling this
subsequence, we have
\[
          \xi_i(n)\to w(n)\quad(n\in\N),
          \quad w\in[-1,1]^\N.
\]
Fix a nonempty finite set $I\subset\N$. If $j_i\ge\max I$, then for every $v\in\cT_{h+1}(\gamma_i)$
and every $x\in\supp v$, we have
\[
 \norm{(x-\xi_i)|_I}_\infty\le\norm{\pi_{j_i}x-\pi_{j_i}\xi_i}_\infty
 \byeq{eq:tag}{\le}\frac{5}{2}d_{j_i}.
\]
Consequently,
\begin{equation}\label{eq:concentration}
 \norm{(x-w)|_I}_\infty
 \le \frac{5}{2} d_{j_i}+\norm{(\xi_i-w)|_I}_\infty
 \to0
\end{equation}
uniformly for $v\in\cT_{h+1}(\gamma_i)$ and $x\in\supp v$. Indeed, $d_{j_i}\to0$ and coordinatewise
convergence on the finite set $I$ is uniform. Only the restrictions $w|_I$ are used here, so $w$ need
not belong to $c_0$.

\Needspace{4\baselineskip}
\textbf{Step}~\textit{2.} Fix $i$ and put $I_i:=I_{\gamma_i}$. By \eqref{eq:concentration},
the restrictions to $I_i$ of points in $\supp w_l$ approach $w|_{I_i}$ uniformly as
$l\to\infty$. To apply Lemma~\ref{lem:local}\textup{(ii)}, we
modify $w_i$ so that it is constant near $w|_{I_i}$ while keeping
the modulus of the modified test at $z_i$ at least $\delta/2$.
Fix a representation of $w_i$ by the operations of Section~\ref{sec:tests}.
For each dyadic $e$ satisfying \eqref{eq:append-test}, round $w|_{I_i}$ to a point $q\in\mathcal
G_e(I_i)$. Then
\[
 \norm{q-w|_{I_i}}_\infty\le \frac{e}{16}\le \frac{e}{8},\quad
 G_{q,e}w_i\in\cT_{h+1}(\gamma_i).
\]
Define
\[
 U_{i,e}(x,p):=\omega_i(p_{\gamma_i})(G_{q,e}w_i)(x).
\]
Both $U_{i,e}$ and $U_i$ belong to $\cT_{h+1}$. For
$v=\sum_{\nu=1}^d a_\nu\zeta_{p_\nu}(x_\nu)$ we have
\begin{align*}
 |(U_{i,e}-U_i)(z_i)|
 &\le |(U_{i,e}-U_i)(z_i-v)|+|(U_{i,e}-U_i)(v)|\\
 &\byeq{eq:test-dual-bound}{\le}2K_{\cT_{h+1}}\norm{z_i-v}_E
       +\norm{R_{q,e}w_i}_\infty\sum_{\nu=1}^d|a_\nu|\\
 &\byeq{eq:flatten}{\le}2K_{\cT_{h+1}}\norm{z_i-v}_E
       +e\Lip(w_i)\sum_{\nu=1}^d|a_\nu|.
\end{align*}
For fixed $i$ and $v$, the second term tends to zero as $e\downarrow0$ through the allowed scales. The
first term can be made arbitrarily small by the density of the linear span of the generators. Hence
$U_{i,e}(z_i)\to U_i(z_i)$ for each $i$. Choosing $e_i$ and the corresponding $q_i$ so that
$|(U_{i,e_i}-U_i)(z_i)|<\delta/2$, we have
\[
 \widetilde w_i:=G_{q_i,e_i}w_i,\quad
 \widetilde U_i:=U_{i,e_i},\quad
 |\widetilde U_i(z_i)|\ge\frac{\delta}{2}.
\]
On $C_i=\{x\in B:\norm{(x-w)|_{I_i}}_\infty<3e_i/8\}$ we have
\[
 \norm{x|_{I_i}-q_i}_\infty<\frac{3e_i}{8}+\frac{e_i}{8}=\frac{e_i}{2},
 \quad \widetilde w_i(x)=w_i(q_i).
\]

\Needspace{4\baselineskip}
\textbf{Step}~\textit{3.} We apply \eqref{eq:concentration} to place the supports of later
functions inside the neighborhoods $C_i$ of Step~2. Put $i_1=1$. Having chosen
$i_1<\cdots<i_{l-1}$, choose $i_l>i_{l-1}$ such that, for each $k<l$,
\[
 j_{i_l}\ge\max I_{i_k},\quad
 \frac{5}{2} d_{j_{i_l}}+
 \norm{(\xi_{i_l}-w)|_{I_{i_k}}}_\infty<\frac{3e_{i_k}}{8}.
\]
Such an $i_l$ exists by Step~1, since the sets $I_{i_k}$ and the numbers $e_{i_k}>0$
are now fixed and $k<l$ ranges over a finite set. For $x\in\supp\widetilde w_{i_l}$
we have, since $\widetilde w_{i_l}\in\cT_{h+1}(\gamma_{i_l})$,
\[
 \norm{(x-w)|_{I_{i_k}}}_\infty
 \byeq{eq:concentration}{\le}\frac{5}{2}d_{j_{i_l}}+
 \norm{(\xi_{i_l}-w)|_{I_{i_k}}}_\infty<\frac{3e_{i_k}}{8}\quad(k<l).
\]
Hence
\[
 \supp\widetilde w_{i_l}\subseteq\bigcap_{k<l}C_{i_k}.
\]
The sets $C_{i_k}$ are relatively open in $B$ and $\widetilde w_{i_k}$ is constant on $C_{i_k}$. We may
therefore apply Lemma~\ref{lem:local}\textup{(ii)} with $u_k=\widetilde w_{i_k}$,
$O_k=C_{i_k}$ and $b_k=1$. Since $\Lip(b_k)=0$, the sum
$\sum_k|c_k|\Lip(b_k)$ vanishes. For fixed $p\in P$, each
$\omega_{i_k}(p_{\gamma_{i_k}})$ is $0$ or $\pm1$. Omitting the
zero coefficients and absorbing the remaining coefficients into the signs, we get
\[
 \sup_{p\in P}\max_{\epsilon_l=\pm1}
 \Lip\left(\sum_{l\in A}\epsilon_l\widetilde U_{i_l}(\cdot,p)\right)
 \le L_{\cT_{h+1}}\quad(A\subset\N\text{ finite}).
\]
Together with $|\widetilde U_{i_l}(z_{i_l})|\ge\delta/2$, this proves \eqref{eq:branch-criterion} for
$V_l=\widetilde U_{i_l}$. In particular, Lemma~\ref{lem:detect}\textup{(ii)} would imply
$\sum_l|\widetilde U_{i_l}(z_{i_l})|^2<\infty$, a contradiction.
This completes the proof of Lemma~\ref{lem:distinct-labels}.
\end{proof}

Suppose now that the label $\gamma$ is fixed. The functions in $\cT_h(\gamma)$ depend only on
the coordinates in $I_\gamma$. Their defining operations, the tail factors in $\cV_h(\gamma)$
and the maps $\omega_i$ in \eqref{eq:branch-tests} may still vary with $i$.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:fixed-label}
Suppose that $(z_i)$ satisfies \eqref{eq:wuc} and $\gamma_i=\gamma=(k,j,\xi)$ for every $i$ in
\eqref{eq:branch-tests}. Then
\[
 \inf_i|U_i(z_i)|=0.
\]
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
Suppose, to the contrary, that $|U_i(z_i)|\ge\delta>0$ for every $i$. Here the set
$I_\gamma$ is fixed, but the factors defining $w_i$ may vary with $i$.
To verify \eqref{eq:branch-criterion}, we expand each $U_i$ as a finite
sum and pass to a subsequence on which one summand stays bounded
away from zero in modulus at the corresponding $z_i$. We shall modify
only this summand.

\Needspace{4\baselineskip}
\textbf{Step}~\textit{1.} Let $I:=I_\gamma$. To separate the operations with fixed parameters
from those whose parameters vary, write
$w_i=u_i b_i$, where $u_i\in\cT_h(\gamma)$. If $\cL=\cT_h$, put $b_i=1$. If $\cL=\cV_h$, take $b_i$ to
be the product of the tail factors in a fixed representation of $w_i$. There are at most $h$ such
factors. Passing to a subsequence, we may write
\[
 u_i=T_{i,l}\cdots T_{i,1}f_\gamma,\quad
 b_i=\prod_{\nu=1}^t b_{i,\nu},\quad 0\le l,t\le h,
\]
where
\[
 T_{i,a}\in\{G_{q_{i,a},e_{i,a}},R_{q_{i,a},e_{i,a}}\},\quad
 b_{i,\nu}\in\{b_{c_\nu,L_{i,\nu}},b_{c_\nu,L_{i,\nu}}-1\}.
\]
Indeed, there are only finitely many choices of $l,t$, of the type at each position, and of
$c_\nu\in\{2^{-a}:a=0,\ldots,h\}$. We may therefore take all these choices independent of $i$. Empty
compositions and products mean $\Id$ and $1$, respectively. Passing to a further subsequence, we may
assume that at each of the finitely many positions in the lists of scales and tail indices,
\begin{align*}
 &e_{i,a}=e_a\ \text{for all }i
                      &&\text{or}&& e_{i,a}\to0,\\
 &L_{i,\nu}=L_\nu\ \text{for all }i
                      &&\text{or}&& L_{i,\nu}\to\infty.
\end{align*}
Indeed, fix a position in one of the lists. If a value occurs infinitely
often, we pass to a subsequence on which that value is constant.
Otherwise each value occurs only finitely often. The dyadic scales
at such a position tend to zero, since only finitely many admissible
scales exceed any given positive number. For a tail index the same
finiteness argument gives $L_{i,\nu}\to\infty$. We repeat this selection
at the finitely many positions. For each fixed scale the grid is finite,
so we can also make the corresponding center independent of $i$.

To isolate the operations at scales tending to zero and the tail factors with indices tending to
infinity, we use the identities
\[
 G_{q,e}=\Id+R_{q,e},\quad b_{c,L}=1+(b_{c,L}-1).
\]
More precisely, let
\begin{align*}
 A:=&\,\{a\le l:e_{i,a}\to0,\ T_{i,a}=G_{q_{i,a},e_{i,a}}\text{ for all }i\},\\
 D:=&\,\{\nu\le t:L_{i,\nu}\to\infty,\ b_{i,\nu}=b_{c_\nu,L_{i,\nu}}\text{ for all }i\}.
\end{align*}
For $A'\subseteq A$ and $D'\subseteq D$, we define
\[
 T^{A'}_{i,a}=
 \begin{cases}
 T_{i,a},&a\notin A,\\
 R_{q_{i,a},e_{i,a}},&a\in A',\\
 \Id,&a\in A\setminus A',
 \end{cases}
 \quad
 b^{D'}_{i,\nu}=
 \begin{cases}
 b_{i,\nu},&\nu\notin D,\\
 b_{c_\nu,L_{i,\nu}}-1,&\nu\in D',\\
 1,&\nu\in D\setminus D'.
 \end{cases}
\]
Since $G_{q,e}$ and $R_{q,e}$ are linear, we may distribute the compositions over sums, keeping the
order of all the operators unchanged. Expanding the products of the tail factors as well, we obtain
\[
 w_i=\sum_{A'\subseteq A}\sum_{D'\subseteq D}
       (T^{A'}_{i,l}\cdots T^{A'}_{i,1}f_\gamma)
       \prod_{\nu=1}^t b^{D'}_{i,\nu}.
\]
Deleting identity operators preserves the order of the scales and can only decrease their sum, so
\eqref{eq:budget} still holds. Omitting factors equal to $1$ leaves at most $h$ tail factors with the
same admissible parameters. In the case $\cL=\cT_h$ there are no tail factors. Thus every summand
belongs to $\cL(\gamma)$.

Enumerate the pairs $(A',D')$ in the same order for every $i$, retaining zero terms.
Multiplication by $\omega_i(p_\gamma)$ gives
\[
 U_i=\sum_{\nu=1}^{J}U_{i,\nu},\quad
 J:=2^{|A|+|D|}\le 2^{2h},\quad U_{i,\nu}\in\cL.
\]
This identity holds on every generator $\zeta_p(x)$. Since all the terms are continuous linear
functionals and the generators have dense linear span, it holds on $E$. In particular,
\[
 \delta\le |U_i(z_i)|\le\sum_{\nu=1}^J |U_{i,\nu}(z_i)|
                  \le J\max_{1\le\nu\le J}|U_{i,\nu}(z_i)|.
\]
\Needspace{4\baselineskip}
\textbf{Step}~\textit{2.} For each $i$, choose $\nu_i$ such that
$|U_{i,\nu_i}(z_i)|=\max_{1\le\nu\le J}|U_{i,\nu}(z_i)|$.
By Step~1, this maximum is at least $\delta/J\ge\delta_0:=2^{-2h}\delta$.
Since the list has fixed length $J$, some $\nu_*$ occurs infinitely often
among the $\nu_i$. Passing to these indices, we have
$|U_{i,\nu_*}(z_i)|\ge\delta_0$ for every $i$. Write
\[
 W_i(x,p):=U_{i,\nu_*}(x,p)=\omega_i(p_\gamma)v_i(x)\beta_i(x),
\]
where $v_i$ is the cylindrical factor and $\beta_i$ is the product of the remaining tail factors.

Suppose that one of the factors retained in $\beta_i$ has $L_{i,\nu}\to\infty$.
Fix such a position $\nu$ and put $L_i=L_{i,\nu}$ and $c=c_\nu$. By Step~1, $c>0$ is independent
of $i$. The factor must be $b_{c,L_i}-1$, since in the expansion each $b_{c,L_i}$ with
$L_i\to\infty$ was replaced by either $1$ or $b_{c,L_i}-1$. Hence
\[
 \supp(v_i\beta_i)\subseteq\supp(b_{c,L_i}-1)
 \subseteq\{\tau_{L_i}\ge c\}.
\]
Since $j_i=j$ and $L_i\to\infty$, Lemma~\ref{lem:tails} with $c_*=c$ implies that
$W_i(z_i)\to0$, contradicting $|W_i(z_i)|\ge\delta_0$. Hence all remaining tail indices
are fixed, so $\beta_i=\beta_0$ is independent of $i$. If all the operations retained in $v_i$
were fixed, we could write $u=v_i\beta_0$ with the same $u\in\cL(\gamma)$ for all $i$.
In this case Lemma~\ref{lem:options} applied to $u$ would give
\[
 \delta_0\le|W_i(z_i)|=|U_{\omega_i}(z_i)|\le\sup_\omega|U_\omega(z_i)|\to0,
\]
again a contradiction, even though the $\omega_i$ may vary.

At least one retained scale must therefore tend to zero. Since the retained scales are nonincreasing,
their last member $e_i$ also tends to zero. By the expansion in Step~1, every operation at such a scale
is a remainder operator. Removing the last operation leaves an admissible composition, so we can write
\[
 v_i=R_{q_i,e_i}u_i',\quad
 u_i'\in\cT_h(\gamma),\quad q_i\in\mathcal G_{e_i}(I).
\]
Since $R_{q_i,e_i}u_i'$ vanishes when $\norm{x|_I-q_i}_\infty\ge e_i$, the formula for $v_i$
gives both a bound on its support and an estimate of its supremum norm,
\begin{align*}
 \supp v_i&\subseteq\{x\in B:\norm{x|_I-q_i}_\infty\le e_i\},\\
 \norm{v_i}_\infty&=\norm{R_{q_i,e_i}u_i'}_\infty
 \byeq{eq:flatten}{\le} e_i\Lip(u_i')\byeq{eq:tag}{\le} 2\cdot4^h e_i.
\end{align*}
\Needspace{4\baselineskip}
\textbf{Step}~\textit{3.} By the compactness of $[-1,1]^I$, pass to a subsequence on which
the centers $q_i$ in Step~2 converge to a point $q_*\in[-1,1]^I$.
We shall make each $v_i$ constant near $q_*$. Since the common
factor $\beta_0$ need not be constant, we shall arrange that the resulting
constants are absolutely summable, so that we can apply
Lemma~\ref{lem:local}\textup{(ii)}. By Step~2 we have
$\norm{v_i}_\infty\le2\cdot4^h e_i$. Since $e_i\to0$, choose
successive indices $i_n$ on this subsequence with
$e_{i_n}\le2^{-n}$. Relabeling, we have
\[
 q_i\to q_*,\quad e_i\le2^{-i},\quad \sum_i e_i\le1.
\]

For fixed $i$, let $\eta_{i,1}\ge\cdots\ge \eta_{i,n_i}>0$ be the retained scales in $v_i$, so
$\eta_{i,n_i}=e_i$. Applying \eqref{eq:append-test} to this representation of $v_i$, we may append
$G_{r,s}$ at any dyadic scale
\[
 0<s<\min\left\{e_i,\ \frac{\ell_j}{2}
                             -\sum_{a=1}^{n_i}\eta_{i,a}\right\}.
\]
Choose $r\in\mathcal G_s(I)$ with $\norm{r-q_*}_\infty\le s/8$. Let
\[
 W_{i,s}(x,p):=\omega_i(p_\gamma)(G_{r,s}v_i)(x)\beta_0(x),\quad
 \cL':=\begin{cases}
 \cT_{h+1},&\cL=\cT_h,\\
 \cV_{h+1},&\cL=\cV_h.
 \end{cases}
\]
Then $W_{i,s},W_i\in\cL'$. Since $\norm{\beta_0}_\infty\le1$ and $|\omega_i|\le1$, for
$v=\sum_{\nu=1}^d a_\nu\zeta_{p_\nu}(x_\nu)$ we have
\begin{align*}
 |(W_{i,s}-W_i)(z_i)|
 &\le |(W_{i,s}-W_i)(z_i-v)|+|(W_{i,s}-W_i)(v)|\\
 &\byeq{eq:test-dual-bound}{\le} 2K_{\cL'}\norm{z_i-v}_E
         +\norm{R_{r,s}v_i}_\infty\sum_{\nu=1}^d |a_\nu|\\
 &\byeq{eq:flatten}{\le} 2K_{\cL'}\norm{z_i-v}_E
         +s\Lip(v_i)\sum_{\nu=1}^d|a_\nu|.
\end{align*}
The estimate is independent of the choice of $r$ and holds for every choice of $\omega_i$,
provided the same $\omega_i$ is used in both tests. For fixed $i$ and
$v$, the limit superior of $|(W_{i,s}-W_i)(z_i)|$ as $s\downarrow0$
is at most $2K_{\cL'}\norm{z_i-v}_E$. Since the linear span of the
generators is dense in $E$, we may take $v$ arbitrarily close to $z_i$.
Thus $W_{i,s}(z_i)\to W_i(z_i)$ for each $i$. More explicitly,
first choose $v$ so that
$2K_{\cL'}\norm{z_i-v}_E<\delta_0/4$. With this $v$ fixed, choose an admissible $s_i$
so small that $s_i\Lip(v_i)\sum_{\nu=1}^d|a_\nu|<\delta_0/4$, and then choose $r_i$
within $s_i/8$ of $q_*$. It follows that
\[
 |W_{i,s_i}(z_i)|\ge |W_i(z_i)|-|(W_{i,s_i}-W_i)(z_i)|
 >\delta_0-\frac{\delta_0}{2}=\frac{\delta_0}{2}.
\]
Thus, putting
\[
 \widehat v_i:=G_{r_i,s_i}v_i,\quad
\widehat W_i(x,p):=\omega_i(p_\gamma)\widehat v_i(x)\beta_0(x),
\]
we have $|\widehat W_i(z_i)|\ge\delta_0/2$ for every $i$.

Put $C_i:=\{x\in B:\norm{x|_I-q_*}_\infty<3s_i/8\}$. If $x\in C_i$, then
$\norm{x|_I-r_i}_\infty<3s_i/8+s_i/8=s_i/2$. Thus $\widehat v_i$ is constant on $C_i$ and, since
$|v_i(r_i)|\le\norm{v_i}_\infty$, we have
\[
 \widehat v_i|_{C_i}=c_i:=v_i(r_i),\quad
 \sum_i|c_i|\le 2\cdot4^h\sum_i e_i<\infty.
\]
The support of $v_i$ in the cube is contained in the closed ball of radius $e_i$ about $q_i$. The last
operation enlarges this support by at most $s_i<e_i$. Hence, for $x\in\supp\widehat v_i$,
\[
 \norm{x|_I-q_*}_\infty
 \le s_i+e_i+\norm{q_i-q_*}_\infty
 \le 2e_i+\norm{q_i-q_*}_\infty.
\]
Hence
\[
 \supp\widehat v_i\subseteq
      \{x\in B:\norm{x|_I-q_*}_\infty\le t_i\},\quad
 t_i:=2e_i+\norm{q_i-q_*}_\infty\to0.
\]
\Needspace{4\baselineskip}
\textbf{Step}~\textit{4.} We use the support estimate in Step~3 to
choose a subsequence for which $\supp\widehat v_{i_l}\subseteq C_{i_k}$
whenever $l>k$. This will allow us to apply Lemma~\ref{lem:local}\textup{(ii)}
to $(\widehat v_{i_k}\beta_0)_k$. Put $i_1=1$. Having chosen $i_1<\cdots<i_{l-1}$,
use $t_i\to0$ and the positivity of $s_{i_1},\ldots,s_{i_{l-1}}$ to choose $i_l>i_{l-1}$ with
\[
 t_{i_l}<\min_{k<l}\frac{3s_{i_k}}{8}.
\]
It follows that
\[
 \bigcup_{l>k}\supp\widehat v_{i_l}\subseteq C_{i_k},\quad
 \widehat v_{i_k}|_{C_{i_k}}=c_{i_k}.
\]
Thus the hypotheses of Lemma~\ref{lem:local}\textup{(ii)} hold with $u_k=\widehat v_{i_k}$,
$b_k=\beta_0$ and $O_k=C_{i_k}$, since $\sum_k|c_{i_k}|\Lip(\beta_0)<\infty$.
For fixed $p\in P$, each $\omega_{i_k}(p_\gamma)$ is a constant in
$\{-1,0,1\}$ as the argument of $\widehat W_{i_k}(\cdot,p)$ varies over $B$.
We omit the terms with zero coefficient and absorb each nonzero coefficient into the
corresponding sign. For any finite $A\subset\N$ we therefore have
\begin{align*}
 \sup_{p\in P}\max_{\epsilon_k=\pm1}
 \Lip\left(\sum_{k\in A}\epsilon_k\widehat W_{i_k}(\cdot,p)\right)
 &\le \sup_i\Lip(\widehat v_i\beta_0)+\Lip(\beta_0)\sum_i|c_i|\\
 &\le L_{\cL'}+2h\,8^h\sum_i e_i<\infty,
\end{align*}
where we used $\Lip(\beta_0)\le h2^h$ and the estimate for $\sum_i|c_i|$ in Step~3.
Choose an integer $C>L_{\cL'}+2h\,8^h\sum_i e_i$. Then every finite
sublist of $(\widehat W_{i_l})_l$ is admissible at $C$. Applying
Lemma~\ref{lem:detect}\textup{(ii)} to $(z_{i_l})_l$ and using
$|\widehat W_{i_l}(z_{i_l})|\ge\delta_0/2$ from Step~3, we obtain
\postdisplaypenalty=10000
\[
 \frac{n\delta_0^2}{4}
 \le\sum_{l=1}^n|\widehat W_{i_l}(z_{i_l})|^2
 \le\sum_{l\ge1}|\widehat W_{i_l}(z_{i_l})|^2<\infty
 \quad(n\in\N).
\]
This is impossible as $n\to\infty$.
This completes the proof of Lemma~\ref{lem:fixed-label}.
\end{proof}

Every sequence of labels admits a constant subsequence or a subsequence
of pairwise distinct labels. These alternatives allow us to apply
Lemma~\ref{lem:fixed-label} and Lemma~\ref{lem:distinct-labels},
respectively, in the proof of the following proposition.

\Needspace{14\baselineskip}
\begin{proposition}\label{prop:no-c0}
For $m\in\N$ and $\lambda\ge10$, every sequence $(z_i)$ in $E=E(m,\lambda)$ satisfies
\[
 \sup_{\substack{A\subset\N\text{ finite}\\ \epsilon_i=\pm1}}
    \left\|\sum_{i\in A}\epsilon_i z_i\right\|_E<\infty
 \quad\Longrightarrow\quad \lim_{i\to\infty}\norm{z_i}_E=0.
\]
In particular, $E$ contains no linear copy of $c_0$.
\end{proposition}

\Needspace{4\baselineskip}
\begin{proof}
Suppose that all finite signed sums of the $z_i$ have norm at most $M$ and that
$\limsup_i\norm{z_i}_E>0$. Choose $\eta>0$ and pass to a subsequence with
$\norm{z_i}_E\ge\eta$ for all $i$. Every finite signed sum of this subsequence is also a
finite signed sum of the original sequence. Thus \eqref{eq:wuc} holds with the same $M$.
Applying Lemma~\ref{lem:detect}\textup{(i)} and relabeling a further subsequence, we find
$h\in\N$, $\cL\in\{\cT_h,\cV_h\}$ and tests as in \eqref{eq:branch-tests} such that
\[
 \inf_i|U_i(z_i)|\ge\delta>0.
\]
If infinitely many distinct labels occur, choose successive indices $i_k$ with the $\gamma_{i_k}$
pairwise distinct. Otherwise, some label occurs infinitely often, and we choose $i_k$ so that
$\gamma_{i_k}$ is constant. By Lemma~\ref{lem:distinct-labels} in the first case and
Lemma~\ref{lem:fixed-label} in the second, we have
\[
 0=\inf_k|U_{i_k}(z_{i_k})|\ge\inf_i|U_i(z_i)|\ge\delta>0,
\]
a contradiction. This proves that the original sequence satisfies $\norm{z_i}_E\to0$.

Let $(e_i^{c_0})$ be the canonical basis of $c_0$. If $T:c_0\to E$ were a linear isomorphism onto its
range, then, since every nonempty finite signed sum of distinct unit vectors in $c_0$ has norm one, the
vectors $z_i=Te_i^{c_0}$ would satisfy
\begin{align*}
 \inf_i\norm{z_i}_E&=\inf_i\norm{Te_i^{c_0}}_E
                    \ge\norm{T^{-1}}^{-1}>0,\\
 \left\|\sum_{i\in A}\epsilon_i z_i\right\|_E
 &=\left\|T\Big(\sum_{i\in A}\epsilon_i e_i^{c_0}\Big)\right\|_E
 \le\norm{T}\left\|\sum_{i\in A}\epsilon_i e_i^{c_0}\right\|_\infty\le\norm{T}
\end{align*}
for every finite $A\subset\N$ and every choice of signs. By the
first assertion of this proposition, the bound $\|T\|$ on the
finite signed sums gives $\norm{z_i}_E\to0$. This contradicts
$\inf_i\norm{z_i}_E\ge\norm{T^{-1}}^{-1}>0$. Hence
$E$ contains no linear copy of $c_0$.
This completes the proof of Proposition~\ref{prop:no-c0}.
\end{proof}

\Needspace{9\baselineskip}
\section{Almost isometric Lipschitz embeddings of \texorpdfstring{\ensuremath{c_0}}{c0}}\label{sec:final}

\Needspace{7\baselineskip}
\subsection{The space \texorpdfstring{$X$}{X} and finite families of norms}

By Proposition~\ref{prop:no-c0}, none of the spaces $E(m,\lambda)$
contains a linear copy of $c_0$. We form an $\ell_2$-sum of suitable
renormings of these spaces. The graph norms below will allow us to
apply Lemma~\ref{lem:transfer} to the operators $Q$ constructed in
Section~\ref{sec:liftings}.

For each $m\in\N$, let
\[
 \lambda_m:=m+10,\quad E_m:=E(m,\lambda_m).
\]
For these parameters, denote the set of selections by $P_m$ and the corresponding maps by $Q_m,g_m$ and
$V_{m,p}$. On $E_m$ consider the graph norm
\begin{equation}\label{eq:graph}
               |z|_m:=\max\{2^{-m}\norm{z}_{E_m},\norm{Q_mz}_\infty\}.
\end{equation}
With $A_m:=\max\{2^{-m},\norm{Q_m}\}$, we have
\[
         2^{-m}\norm{z}_{E_m}\le |z|_m\le A_m\norm{z}_{E_m}.
\]
Define
\begin{equation}\label{eq:host}
 X:=\left(\bigoplus_{m=1}^{\infty}(E_m,|\cdot|_m)\right)_{\ell_2},
       \quad \norm{z}_X:=\left(\sum_{m\ge1}|z_m|_m^2\right)^{\frac{1}{2}},
\end{equation}
and let $\iota_m:E_m\to X$ be the canonical inclusion.

We first verify that $X$ contains no linear copy of $c_0$.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:host}
The space $X$ defined by \eqref{eq:host} is a separable infinite-dimensional Banach space and contains
no linear copy of $c_0$.
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}
By Lemma~\ref{lem:separable}, each $E_m$ is separable. The inequalities following
\eqref{eq:graph} show that $(E_m,|\cdot|_m)$ is again a separable Banach space.
In particular, the $\ell_2$-sum in \eqref{eq:host} is complete. For each $m$, fix a
countable dense subset $D_m$ of $E_m$ containing $0$. If $z=(z_m)_m\in X$, then
\[
 \left\|z-\sum_{m=1}^n\iota_m z_m\right\|_X^2
 \byeq{eq:host}{=}\sum_{m>n}|z_m|_m^2\longrightarrow0.
\]
Thus, given $\eta>0$, we can choose $n$ so that the norm of the tail is less than $\eta/2$.
Approximating $z_m$ in $|\cdot|_m$ by an element of $D_m$ within $\eta/(2\sqrt n)$ for each $m\le n$,
we see that the set
\[
 \bigcup_{n\ge1}\left\{\sum_{m=1}^n \iota_m d_m:d_m\in D_m,\ 1\le m\le n\right\}
\]
is countable and dense in $X$.

To see that $E_m\ne\{0\}$ for every $m$, fix $m$ and take $\gamma=(1,0,\xi)$, where $\xi$ is the empty
tuple in $\Xi_0$. Put $w:=(\{\gamma\},1)\in\Omega_m$ and define $p\in P_m$ by
\[
 p_\gamma:=e_w,\quad p_{\gamma'}:=0\quad(\gamma'\ne\gamma).
\]
Since $\theta_0(1)=v_{0,\xi}(e_1)=1$, we have $f_\gamma(e_1)=1$.
Consequently, by Lemma~\ref{lem:read}\textup{(ii)} and the choice of $p$,
\[
 Q_mV_{m,p}(e_1)=J_pg_m(e_1)
   \byeq{eq:program}{=} \sum_{\gamma'\in\Gamma} f_{\gamma'}(e_1)p_{\gamma'}
   =f_\gamma(e_1)e_w=e_w\ne0.
\]
Thus $X$ has infinitely many nonzero summands, so $\dim X=\infty$.

To exclude linear copies of $c_0$, suppose that a sequence
$z_i=(z_{i,m})_{m\ge1}$ satisfies \eqref{eq:wuc} in $X$ with constant $M$.
The seminorms $s_m(z)=|z_m|_m$ satisfy the hypothesis of Lemma~\ref{lem:square}
by \eqref{eq:host}. Thus $\limsup_i|z_{i,m}|_m>0$ for some $m$.
Fix this $m$ and pass to a subsequence for which
\[
 \delta:=\inf_i |z_{i,m}|_m>0.
\]
Since the $m$-th coordinate projection has norm one, for each finite $A\subset\N$ and each choice of signs we have
\[
 \left|\sum_{i\in A}\epsilon_i z_{i,m}\right|_m^2
 \le\sum_{n\ge1}\left|\sum_{i\in A}\epsilon_i z_{i,n}\right|_n^2
  \byeq{eq:host}{=}\left\|\sum_{i\in A}\epsilon_i z_i\right\|_X^2.
\]
We now pass from the graph norm to the original norm of $E_m$. For each
$z_{i,m}$ we use $|z_{i,m}|_m\le A_m\norm{z_{i,m}}_{E_m}$. For the
signed sums we use $\norm{z}_{E_m}\le 2^m|z|_m$ from \eqref{eq:graph}
and the bound for the coordinate projection. We obtain
\begin{align*}
 \inf_i\norm{z_{i,m}}_{E_m}
 &\ge A_m^{-1}\inf_i|z_{i,m}|_m=\frac{\delta}{A_m},\\
 \left\|\sum_{i\in A}\epsilon_i z_{i,m}\right\|_{E_m}
 &\le 2^m\left|\sum_{i\in A}\epsilon_i z_{i,m}\right|_m
 \le2^m\left\|\sum_{i\in A}\epsilon_i z_i\right\|_X
 \byeq{eq:wuc}{\le}2^mM.
\end{align*}
By Proposition~\ref{prop:no-c0}, the uniform bound on the signed sums implies
$\norm{z_{i,m}}_{E_m}\to0$, contradicting the lower bound $\delta/A_m>0$. Hence no sequence in $X$
satisfies \eqref{eq:wuc}. In particular, $X$ contains no linear copy of $c_0$.
This completes the proof of Lemma~\ref{lem:host}.
\end{proof}

We now apply Lemma~\ref{lem:block} to the norms obtained by
Lemma~\ref{lem:transfer}. The choice of the summand and the blocks may
depend on the family of norms. Once we have made this choice, the same
embedding works for every norm in the family, with a possibly different
normalizing scalar for each norm.

\Needspace{7\baselineskip}
\begin{proposition}\label{prop:finite}
Let $N_1,\ldots,N_r\in\cN(X)$, where $r\in\N$, and let $0<\varepsilon<1$. Then there exist a single map
$F:c_0\to X$ with $F(0)=0$ and positive numbers $s_1,\ldots,s_r$ such that
\begin{equation}\label{eq:finite}
 (1-\varepsilon)s_i\norm{x-y}_\infty
 \le N_i(F(x)-F(y))
 \le (1+\varepsilon)s_i\norm{x-y}_\infty
\end{equation}
for all $x,y\in c_0$ and $1\le i\le r$.
\end{proposition}

\Needspace{4\baselineskip}
\begin{proof}
\textbf{Step}~\textit{1.} For each $m\in\N$ we construct $r$ norms on $c_0(\Omega_m)$ from the restrictions
$N_i|_{\iota_m E_m}$, $1\le i\le r$. To apply Lemma~\ref{lem:block} for all sufficiently
large $m$, we keep the equivalence constants independent of $m$.

For each $1\le i\le r$, put
\[
 a_i:=\inf_{\norm{z}_X=1}N_i(z)>0,\quad
 M_i:=a_i^{-1}N_i,\quad R:=\max_{1\le i\le r}\sup_{\norm{z}_X=1}M_i(z).
\]
The equivalence of each $N_i$ to $\norm{\cdot}_X$ gives $a_i>0$. Since the family is finite,
$R<\infty$. On $S_X$ we have $1\le M_i(z)\le R$ for every $i$.
By the homogeneity of $M_i$, it follows that
$\norm{\cdot}_X\le M_i\le R\norm{\cdot}_X$ on $X$. Hence, by
\eqref{eq:graph} and \eqref{eq:host}, we have for each $m$
\[
 |z|_m\le M_i(\iota_m z)\le R|z|_m\quad(z\in E_m).
\]
In view of the definition of $|\cdot|_m$, we may apply Lemma~\ref{lem:transfer} for each $i$ and $m$ with
\[
 E=E_m,\quad U=c_0(\Omega_m),\quad
 (\nu,Q,t)=(M_i\circ\iota_m,Q_m,2^{-m}).
\]
For each pair $(i,m)$, denote the resulting norm on $c_0(\Omega_m)$
by $\Psi_{i,m}$.
For $u\in c_0(\Omega_m)$ and $z\in E_m$, the estimates in \eqref{eq:transfer} take the form
\begin{equation}\label{eq:loss}
 \begin{split}
   \norm{u}_\infty\le&\Psi_{i,m}(u)\le R\norm{u}_\infty,\\
   |M_i(\iota_m z)-\Psi_{i,m}(Q_m z)| \le& R\,2^{-m}\norm{z}_{E_m}.
 \end{split}
\end{equation}

Let $\tau_m:=m^{-1/2}$. If $m>25$ and $\sqrt m>r\log R$, then by $1-t\le e^{-t}$,
\[
       \tau_m<\frac{1}{5},\quad R^r(1-\tau_m)^m
                   \le R^r e^{-\sqrt m}<1.
\]
For each $m$ satisfying these two inequalities we proceed as follows.
Recall that $\Gamma$ is the set of labels defined in
Section~\ref{sec:ramps}. The space $E_m$ and the operator $Q_m$ are the same for all $p\in P_m$.
In particular, all the norms $\Psi_{i,m}$ in \eqref{eq:loss} are fixed before $p$ is chosen.
Applying Lemma~\ref{lem:block} to these $r$ norms with $\tau=\tau_m$ gives a single
selection $p=p(m)\in P_m$ and scalars $b_i=b_i(m)\in[1,R]$ such that
\[
 (1-5\tau_m)b_i\norm{u}_\infty\le
 \Psi_{i,m}(J_pu)\le(1+\tau_m)b_i\norm{u}_\infty
\]
for all $u\in c_0(\Gamma)$ and $1\le i\le r$.

\Needspace{4\baselineskip}
\textbf{Step}~\textit{2.} For the selection $p=p(m)$ of Step~1, Lemma~\ref{lem:read}\textup{(ii)}
gives a lifting $V_{m,p}$ of $J_pg_m$ with Lipschitz constant at most $3$. To estimate
the error in passing from $\Psi_{i,m}$ back to $M_i$, put
\[
 F_m:=\iota_m V_{m,p}:c_0\to X.
\]
For distinct $x,y\in c_0$, let
\[
 z:=V_{m,p}(x)-V_{m,p}(y),\quad u:=g_m(x)-g_m(y),\quad
 D:=\norm{x-y}_\infty.
\]
By $Q_mV_{m,p}=J_pg_m$, the linearity of $Q_m$ and $J_p$, and the
bound $\Lip(V_{m,p})\le3$, we have
\[
 Q_mz=J_pg_m(x)-J_pg_m(y)=J_pu,\qquad
 \norm{z}_{E_m}\le3D,\qquad F_m(x)-F_m(y)=\iota_m z.
\]
We apply the second inequality in \eqref{eq:loss} to this difference
$z$ of two lifts. The resulting error bound is independent of $\norm{Q_m}$. Indeed,
\begin{align*}
 \big|M_i(\iota_m z)-\Psi_{i,m}(J_pu)\big|
 &=\big|M_i(\iota_m z)-\Psi_{i,m}(Q_mz)\big|\\
 &\byeq{eq:loss}{\le} R\,2^{-m}\norm{z}_{E_m}\le3R\,2^{-m}D.
\end{align*}
It remains to estimate $\Psi_{i,m}(J_pu)$. Applying the lower and upper
bounds of Step~1 to $u=g_m(x)-g_m(y)$, we obtain
\begin{align*}
 M_i(\iota_m z)&\ge\Psi_{i,m}(J_pu)-3R\,2^{-m}D\\
 &\byeq{eq:block}{\ge}(1-5\tau_m)b_i\norm{u}_\infty-3R\,2^{-m}D,\\
 M_i(\iota_m z)&\le\Psi_{i,m}(J_pu)+3R\,2^{-m}D\\
 &\byeq{eq:block}{\le}(1+\tau_m)b_i\norm{u}_\infty+3R\,2^{-m}D.
\end{align*}
On the other hand, applying \eqref{eq:g-bounds} to $g_m$ with $\lambda=\lambda_m$ gives
\[
 1-\Delta_{\lambda_m}\le\frac{\norm{u}_\infty}{D}\le1+\Delta_{\lambda_m}.
\]
We divide both bounds for $M_i(\iota_m z)$ by $b_iD$ and substitute
the corresponding bounds for $\norm{u}_\infty/D$. Since $1-5\tau_m>0$
and $b_i\ge1$, the error term is at most $3R\,2^{-m}/b_i\le3R\,2^{-m}$.
Thus
\begin{equation}\label{eq:final}
 \begin{split}
 (1-5\tau_m)(1-\Delta_{\lambda_m})-3R\,2^{-m} \le& \frac{M_i(F_m(x)-F_m(y))}{b_i\norm{x-y}_\infty}\\
 \le& (1+\tau_m)(1+\Delta_{\lambda_m})+3R\,2^{-m}.
 \end{split}
\end{equation}
\Needspace{4\baselineskip}
\textbf{Step}~\textit{3.} The two outer terms in \eqref{eq:final} depend only on $m$ and $R$.
We estimate their distances from $1$ in order to choose $m$ independently of $i,x$ and $y$.
Put
\[
 \Delta:=\Delta_{\lambda_m},\quad \eta_m:=5\tau_m+\Delta+3R\,2^{-m}.
\]
Since $0<\Delta<1$,
\begin{align*}
 1-(1-5\tau_m)(1-\Delta)=&5\tau_m+\Delta-5\tau_m\Delta
                                  \le5\tau_m+\Delta,\\
 (1+\tau_m)(1+\Delta)-1=&\tau_m(1+\Delta)+\Delta
                                  \le2\tau_m+\Delta.
\end{align*}
Since $N_i=a_iM_i$, the middle term in \eqref{eq:final} equals
$N_i(F_m(x)-F_m(y))/(a_ib_i\norm{x-y}_\infty)$. Adding $3R\,2^{-m}$
to each of the two bounds for the deviations from $1$, we obtain the
same upper bound $\eta_m$ for every $i$ and every pair $x\ne y$. Hence
\begin{equation}\label{eq:uniform-error}
 \max_{1\le i\le r}\ \sup_{x\ne y}
 \left|\frac{N_i(F_m(x)-F_m(y))}{a_i b_i\norm{x-y}_\infty}-1\right|
 \le\eta_m.
\end{equation}
As $m\to\infty$,
\[
 \eta_m=\frac{5}{\sqrt m}+\frac{4}{m+10}+4e^{-(m+10)}
                       +3R\,2^{-m}\to0.
\]
The first two conditions below allow us to make the selection in
Step~1, and the third controls the error in \eqref{eq:uniform-error}.
Choose a single $m$ large enough that
\[
 \tau_m<\frac{1}{5},\quad R^r e^{-\sqrt m}<1,\quad\eta_m<\varepsilon.
\]
Fix such an $m$, and put $F:=F_m$ and $s_i:=a_i b_i(m)$. We have $F(0)=0$ since $V_{m,p}(0)=0$.
Multiplying the bounds in \eqref{eq:uniform-error} by $s_i\norm{x-y}_\infty$ gives \eqref{eq:finite}
simultaneously for all $i$ and all $x\ne y$. For $x=y$, all three terms vanish.
This completes the proof of Proposition~\ref{prop:finite}.
\end{proof}

\Needspace{6\baselineskip}
\begin{remark}\label{rem:uniform}
The choice of $m$ depends only on $R$, $r$ and $\varepsilon$. The selection $p$ may depend on the norms
$N_1,\ldots,N_r$, but once chosen it works for every pair $x,y\in c_0$.
\end{remark}

\Needspace{4\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $X$ be the space in \eqref{eq:host}. By Lemma~\ref{lem:host}, $X$ is separable
and infinite dimensional and contains no linear copy of $c_0$.

\textup{(i)} Fix $N\in\cN(X)$ and $0<\varepsilon<1$. Taking $r=1$ and $N_1=N$ in
Proposition~\ref{prop:finite}, let $F$ and $s_1>0$ be as in \eqref{eq:finite}. Put
\[
 H:=H_{N,\varepsilon}:=s_1^{-1}F.
\]
For all $x,y\in c_0$, the homogeneity of $N$ gives
\[
 (1-\varepsilon)\norm{x-y}_\infty
 \byeq{eq:finite}{\le}\frac{N(F(x)-F(y))}{s_1}
 =N(H(x)-H(y))
 \byeq{eq:finite}{\le}(1+\varepsilon)\norm{x-y}_\infty.
\]
Here the same scalar $s_1$ works for every pair $x,y\in c_0$.
This proves part~\textup{(i)}.

\textup{(ii)} We first transfer the embedding in part~\textup{(i)} to
an arbitrary isomorph of $X$. We shall then compose it with an
embedding of a separable metric space into $c_0$ of distortion at most
$2$. Accordingly, fix $K>2$ and choose $\varepsilon$ depending only
on $K$ so that
\[
 0<\varepsilon<\frac{K-2}{K+2},
 \quad \frac{2(1+\varepsilon)}{1-\varepsilon}<K.
\]
For any $Y\cong X$, choose a linear isomorphism $T:X\to Y$. The pullback norm $N_T$ satisfies
\[
 \norm{T^{-1}}^{-1}\norm{z}_X\le N_T(z):=\norm{Tz}_Y
                             \le\norm{T}\norm{z}_X.
\]
Hence $N_T\in\cN(X)$ and $T:X_{N_T}\to Y$ is a surjective linear isometry.
Apply part~\textup{(i)} with $N=N_T$ and the value of $\varepsilon$ fixed
above. Put $H_Y:=T\circ H_{N_T,\varepsilon}$. By the linearity of $T$,
\[
 \norm{H_Y(x)-H_Y(y)}_Y
 = N_T\big(H_{N_T,\varepsilon}(x)-H_{N_T,\varepsilon}(y)\big).
\]
Substituting the bounds in \eqref{eq:goal} for the $N_T$-norm on the
right, we obtain, for all $x,y\in c_0$,
\[
 (1-\varepsilon)\norm{x-y}_\infty
 \le\norm{H_Y(x)-H_Y(y)}_Y
 \le(1+\varepsilon)\norm{x-y}_\infty.
\]
In particular, the constants in these estimates are independent of $\norm{T}\norm{T^{-1}}$.

Now let $M$ be a separable metric space. If $M$ has at most one point, any map of $M$ into $Y$
has distortion one by our convention. Assume that $M$ has at least two points.
By the theorem of Kalton and Lancien \cite[Theorem~2.8]{KL}, there is a bi-Lipschitz embedding
$A:M\to c_0$ with $\dist(A)\le2$. Multiplying $A$ by $\Lip(A^{-1})$
if necessary, we may assume that, for all $x,y\in M$,
\[
 d_M(x,y)\le\norm{A(x)-A(y)}_\infty\le2d_M(x,y).
\]
Put $G:=H_Y\circ A$. Since $T:X_{N_T}\to Y$ is an isometry, we may apply
\eqref{eq:goal} with $N=N_T$ to $A(x),A(y)\in c_0$. Together with the bounds for $A$, this gives
\begin{align*}
 (1-\varepsilon)d_M(x,y)
 &\le (1-\varepsilon)\norm{A(x)-A(y)}_\infty\\
 &\byeq{eq:goal}{\le} \norm{G(x)-G(y)}_Y
 \byeq{eq:goal}{\le}(1+\varepsilon)\norm{A(x)-A(y)}_\infty\\
 &\le 2(1+\varepsilon)d_M(x,y).
\end{align*}
Since $1-\varepsilon>0$, $G$ is one-to-one. The lower bound for $\norm{G(x)-G(y)}_Y$ gives
$d_M(G^{-1}u,G^{-1}v)\le(1-\varepsilon)^{-1}\norm{u-v}_Y$ for $u,v\in G(M)$. Hence
\[
 \Lip(G)\le2(1+\varepsilon),\quad
 \Lip(G^{-1})\le\frac{1}{1-\varepsilon},\quad
 \dist(G)\le\frac{2(1+\varepsilon)}{1-\varepsilon}<K.
\]

\Needspace{8\baselineskip}
Finally, let $Z\cong Y$. Then $Z\cong X$, so $Z$ is separable. Taking $M=Z$, we may
regard $G$ as a bi-Lipschitz bijection of $Z$ onto the subset $A_{Y,Z}:=G(Z)$ of $Y$.
By the definition of the Lipschitz distance,
\[
             d_{\mathrm L}(Z,A_{Y,Z})\le\dist(G)<K.
\]
Since $K$ is independent of the ordered pair $Y,Z\cong X$, every linear isomorph of $X$ is Lipschitz $K$-elastic.
This completes the proof of Theorem~\ref{thm:main}.
\end{proof}

For each equivalent norm $N$ on $X$, Theorem~\ref{thm:main}\textup{(i)}
gives $\bl(c_0,X_N)=1$. We show that no embedding attains this infimum.

\Needspace{14\baselineskip}
\begin{corollary}\label{cor:nonattainment}
For every $N\in\cN(X)$ and every bi-Lipschitz embedding $F:c_0\to X_N$,
\[
                  \bl(c_0,X_N)=1<\dist_N(F).
\]
\end{corollary}

\Needspace{4\baselineskip}
\begin{proof}
Fix $N\in\cN(X)$ and $0<\varepsilon<1$. For the map $H=H_{N,\varepsilon}$ in
Theorem~\ref{thm:main}\textup{(i)}, the Lipschitz constants of $H$ and of its inverse
on $H(c_0)$ are bounded by $1+\varepsilon$ and $(1-\varepsilon)^{-1}$, respectively.
Since the distortion of every bi-Lipschitz embedding of $c_0$ is at least one,
\[
 1\le\bl(c_0,X_N)\le\dist_N(H)
 \byeq{eq:goal}{\le}\frac{1+\varepsilon}{1-\varepsilon}.
\]
Taking the infimum over $0<\varepsilon<1$ gives
\[
 1\le\bl(c_0,X_N)\le\inf_{0<\varepsilon<1}\frac{1+\varepsilon}{1-\varepsilon}=1.
\]
We have shown that $\bl(c_0,X_N)=1$. Suppose this infimum is
attained by a bi-Lipschitz embedding $F:c_0\to X_N$. Thus $F$ has distortion one. Taking $F^{-1}$ on
$F(c_0)$, we have $\Lip(F)\Lip(F^{-1})=1$. Hence, for every $x\ne y$ in $c_0$,
\[
 \Lip(F)=\frac{1}{\Lip(F^{-1})}
 \le\frac{N(F(x)-F(y))}{\norm{x-y}_\infty}
 \le\Lip(F).
\]
In particular, $N(F(x)-F(y))=\Lip(F)\norm{x-y}_\infty$ for every pair $x,y$.
It follows that the map
\[
 x\longmapsto\frac{F(x)-F(0)}{\Lip(F)}
\]
is an isometric embedding fixing $0$. Applying the result of Godefroy
and Kalton \cite[Corollary~3.3]{GK} to this isometric embedding of
the separable space $c_0$, we obtain a
linear isometry $T:c_0\to X_N$. To pass back to the original norm of $X$,
choose $0<a\le b$ with $a\norm{\cdot}_X\le N\le b\norm{\cdot}_X$.
Since $N(Tx)=\norm{x}_\infty$, it follows that for every $x\in c_0$,
\[
 b^{-1}\norm{x}_\infty=b^{-1}N(Tx)\le\norm{Tx}_X
 \le a^{-1}N(Tx)=a^{-1}\norm{x}_\infty.
\]
Hence $T(c_0)$ is a linear copy of $c_0$ in $X$, contrary to Lemma~\ref{lem:host}.
This completes the proof of Corollary~\ref{cor:nonattainment}.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Compact and countable families of norms}\label{sec:families}

We now ask to what extent Proposition~\ref{prop:finite} extends to
infinite families of equivalent norms.
For each nonempty family $\mathcal F\subseteq\cN(X)$, define
\[
      D(\mathcal F):=\inf_{F:c_0\hookrightarrow X}
                        \sup_{N\in\mathcal F}\dist_N(F),
\]
where the infimum is taken over all bi-Lipschitz embeddings of $c_0$ into $X$. We equip $\cN(X)$ with the metric of uniform convergence on the unit
ball of $X$, given by
\[
    d(N,N'):=\sup_{\norm{z}_X\le1}|N(z)-N'(z)|.
\]

By Proposition~\ref{prop:finite}, $D(\mathcal F)=1$ whenever
$\mathcal F$ is finite. We use a finite net to obtain the same
conclusion for compact families.

\Needspace{15\baselineskip}
\begin{theorem}\label{thm:compact}
Let $X$ be the space defined in \eqref{eq:host}. If $\mathcal F\subseteq\cN(X)$ is nonempty and compact, then
\[
 D(\mathcal F)=1.
\]
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}
For each $N\in\cN(X)$ let $a(N):=\inf_{\norm{z}_X=1}N(z)$. The equivalence of $N$ and
$\norm{\cdot}_X$ gives $a(N)>0$. For $N,N'\in\cN(X)$ and
$\norm{z}_X=1$ we have
\[
 N(z)\ge N'(z)-d(N,N')\ge a(N')-d(N,N').
\]
We take the infimum over $z\in S_X$ and interchange $N$ and $N'$ to
obtain the reverse estimate. By homogeneity, the supremum of
$|N-N'|$ over the unit ball is the same as over $S_X$. Hence
\[
 a(N)>0,\quad
 |a(N)-a(N')|\le\sup_{\norm{z}_X=1}|N(z)-N'(z)|=d(N,N').
\]
Thus $a(\cdot)$ is continuous. Since $\mathcal F$ is compact and
$a(N)>0$ for every $N\in\mathcal F$, we have
$a:=\min_{N\in\mathcal F}a(N)>0$. Fix $0<\eta<1$ and
choose a finite $a\eta$-net $\{N_1,\ldots,N_r\}\subseteq\mathcal F$. For each $N\in\mathcal F$, choose
$i=i(N)$ with $d(N,N_i)\le a\eta$. Since $N_i(z)\ge a\norm{z}_X$, homogeneity gives,
for every $z\in X$,
\begin{align*}
 |N(z)-N_i(z)|\le& d(N,N_i)\norm{z}_X\le a\eta\norm{z}_X\le\eta N_i(z),\\
 (1-\eta)N_i(z)\le& N(z)\le (1+\eta)N_i(z).
\end{align*}
Apply Proposition~\ref{prop:finite} to $N_1,\ldots,N_r$ with $\varepsilon=\eta$, and
let $F,s_1,\ldots,s_r$ be as in \eqref{eq:finite}. For $x,y\in c_0$, put $z:=F(x)-F(y)$.
For each $N\in\mathcal F$, the index $i=i(N)$ is independent of
$x$ and $y$. Applying the comparison between $N$ and $N_i$ to $z$
and then using \eqref{eq:finite} for the same map $F$, we obtain
\begin{align*}
 N(F(x)-F(y))&\ge(1-\eta)N_i(z)
 \byeq{eq:finite}{\ge}(1-\eta)^2s_i\norm{x-y}_\infty,\\
 N(F(x)-F(y))&\le(1+\eta)N_i(z)
 \byeq{eq:finite}{\le}(1+\eta)^2s_i\norm{x-y}_\infty.
\end{align*}
For each fixed $N$, the factor $s_i$ is the same in the two bounds and cancels in the quotient defining
the distortion. Hence
\[
 1\le D(\mathcal F)\le\sup_{N\in\mathcal F}\dist_N(F)
            \le\left(\frac{1+\eta}{1-\eta}\right)^2.
\]
Although the net and the map $F$ may depend on $\eta$, the quantity
$D(\mathcal F)$ does not. Letting $\eta\downarrow0$ gives
$D(\mathcal F)\le1$. The reverse inequality follows since every
bi-Lipschitz embedding of $c_0$ has distortion at least one.
This completes the proof of Theorem~\ref{thm:compact}.
\end{proof}

For $R>1$, we define
\[
 \cN_R(X):=\{N\in\cN(X):\norm{\cdot}_X\le N\le R\norm{\cdot}_X\}.
\]
The conclusion for compact families need not hold for countable ones. In fact, a countable subfamily of
$\cN_R(X)$ can have the same optimal distortion $R$ as the whole family.

\Needspace{15\baselineskip}
\begin{theorem}\label{thm:countable}
Let $X$ be the space in \eqref{eq:host}. For each $R>1$ there exists a countable family $\mathcal
F_R\subseteq\cN_R(X)$ for which
\[
              D(\mathcal F_R)=D(\cN_R(X))=R.
\]
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}
Fix a bi-Lipschitz embedding $F:c_0\to X$. For every $N\in\cN_R(X)$ and $x\ne y$ in $c_0$, we have
\[
 \frac{\norm{F(x)-F(y)}_X}{\norm{x-y}_\infty}
 \le\frac{N(F(x)-F(y))}{\norm{x-y}_\infty}
 \le R\frac{\norm{F(x)-F(y)}_X}{\norm{x-y}_\infty}.
\]
Write $L_N(F)$ and $l_N(F)$ for the supremum and the infimum, respectively, of the
middle quotient over all $x\ne y$. Taking the infimum in the first inequality and the
supremum in the second gives
\[
 0<l_{\norm{\cdot}_X}(F)\le l_N(F),\qquad L_N(F)\le R L_{\norm{\cdot}_X}(F).
\]
Consequently,
\[
 \sup_{N\in\cN_R(X)}\dist_N(F)
 =\sup_{N\in\cN_R(X)}\frac{L_N(F)}{l_N(F)}
 \le R\frac{L_{\norm{\cdot}_X}(F)}{l_{\norm{\cdot}_X}(F)}
 =R\dist_{\norm{\cdot}_X}(F).
\]
Taking the infimum over $F$ and using Corollary~\ref{cor:nonattainment} gives
\[
 D(\cN_R(X))
 \le\inf_{F:c_0\hookrightarrow X}R\dist_{\norm{\cdot}_X}(F)
 =R\bl(c_0,X)=R.
\]

To prove the reverse inequality, we construct a countable family
$\mathcal F_R\subseteq\cN_R(X)$ for which every bi-Lipschitz embedding
$F:c_0\to X$ satisfies $\sup_{N\in\mathcal F_R}\dist_N(F)\ge R$.
We first choose a countable norming family in $X^*$. Since $X$ is
separable, there exists a dense sequence $(u_n)$ in $S_X$. By the Hahn--Banach theorem, for each $n$
there is a $\varphi_n\in S_{X^*}$ such that $\varphi_n(u_n)=1$. Given $u\in S_X$, we have
$\varphi_n(u)=1+\varphi_n(u-u_n)\ge1-\norm{u-u_n}_X$. Hence
\[
 1=1-\inf_n\norm{u-u_n}_X
   \le\sup_n\varphi_n(u)\le\sup_n|\varphi_n(u)|\le1.
\]
For $z\ne0$, apply the equality on $S_X$ to $z/\norm{z}_X$.
By homogeneity, $\sup_n|\varphi_n(z)|=\norm{z}_X$ for every $z\in X$,
including $z=0$. Define
\[
 N_n(z):=\max\{\norm{z}_X,R|\varphi_n(z)|\},\quad
 \mathcal F_R:=\{N_n:n\in\N\}\subseteq\cN_R(X).
\]
Each $N_n$ is the maximum of a norm and a seminorm, so it is a norm. Since $\norm{\varphi_n}=1$ for every $n$, we have
\[
 \norm{z}_X\le N_n(z)\le R\norm{z}_X,\quad
 \sup_n N_n(z)=R\sup_n|\varphi_n(z)|=R\norm{z}_X.
\]

Fix a bi-Lipschitz embedding $F:c_0\to X$, and let $L:=\Lip(F)$ denote its Lipschitz constant with
respect to $\norm{\cdot}_X$. Let
\[
 L_n:=\sup_{x\ne y}\frac{N_n(F(x)-F(y))}{\norm{x-y}_\infty},
 \quad
 l_n:=\inf_{x\ne y}\frac{N_n(F(x)-F(y))}{\norm{x-y}_\infty}.
\]
For the upper Lipschitz constants, the two suprema range over the product of $\N$ and
the set of distinct pairs in $c_0$. Thus we may take the supremum over $n$ first. By the
identity for $\sup_n N_n(z)$,
\begin{align*}
 \sup_n L_n
 &=\sup_{x\ne y}\frac{\sup_n N_n(F(x)-F(y))}{\norm{x-y}_\infty}\\
 &=R\sup_{x\ne y}\frac{\norm{F(x)-F(y)}_X}{\norm{x-y}_\infty}=RL.
\end{align*}
We next show that $l_n\le L$ for every $n$. It suffices to find two
distinct points $x,y\in c_0$ such that
$N_n(F(x)-F(y))=\norm{F(x)-F(y)}_X$. To find such a pair, fix $n$ and put
\[
 S:=\{x\in\operatorname{span}\{e_1,e_2\}:\norm{x}_\infty=1\},\quad
 h_n(x):=\varphi_n(F(x)-F(-x)).
\]
The set $S$, being the boundary of the square $[-1,1]^2$, is connected. Since $h_n$ is continuous and
odd, $h_n(S)$ is an interval symmetric about $0$ and therefore contains $0$. Thus there exists $x_n\in
S$ such that
\[
 h_n(x_n)=0,\quad \norm{x_n-(-x_n)}_\infty=2.
\]
Since $N_n\ge\norm{\cdot}_X$ and $F$ is bi-Lipschitz, $l_n>0$. Moreover, the second term in the maximum
defining $N_n$ vanishes at $F(x_n)-F(-x_n)$. It follows that
\[
 0<l_n\le\frac{N_n(F(x_n)-F(-x_n))}{2}
        =\frac{\norm{F(x_n)-F(-x_n)}_X}{2}\le L.
\]
The pair just constructed may depend on $n$, but the bound $l_n\le L$ holds for every $n$.
Combining it with $\sup_nL_n=RL$ gives
\[
 \sup_n\dist_{N_n}(F)=\sup_n\frac{L_n}{l_n}
 \ge\sup_n\frac{L_n}{L}=\frac{\sup_n L_n}{L}=R.
\]
Taking the infimum over $F$ and using $\mathcal F_R\subseteq\cN_R(X)$, we conclude that
\[
 R\le D(\mathcal F_R)\le D(\cN_R(X))\le R.
\]
This completes the proof of Theorem~\ref{thm:countable}.
\end{proof}

\Needspace{6\baselineskip}
\begin{remark}
By Proposition~\ref{prop:finite}, every nonempty finite subfamily of $\mathcal F_R$ has optimal
distortion one. Combining this with Theorem~\ref{thm:countable}, we obtain
\[
 \sup_{\substack{\varnothing\ne\mathcal G\subseteq\mathcal F_R\\
                 |\mathcal G|<\infty}}
        \inf_F\,\max_{N\in\mathcal G}\dist_N(F)
 =1<R=\inf_F\,\sup_{N\in\mathcal F_R}\dist_N(F).
\]
Both infima are taken over all bi-Lipschitz embeddings $F:c_0\to X$.
\end{remark}

\Needspace{38\baselineskip}
\section*{AI Declaration}
During the preparation of this work, the authors used OpenAI Codex
to assist with language editing and the refinement of mathematical
arguments. The authors take full responsibility for the content of
this paper.

\end{document}